%% file: paperM.tex
\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\input{preambleM}
\hypersetup{pdftitle={Modular points in the asymptotic spectrum of rational tensors},pdfauthor={Tokuhiro Eto},pdfsubject={MSC2020: 15A69; 68Q17, 20C30, 11J68},pdfkeywords={asymptotic spectrum of tensors, quantum functionals, laminar families, arithmetic tensor geometry, modular preorder, flattening rank}}

\usepackage{placeins}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\Irr}{\mathcal{I}}
\newcommand{\IrrQ}{\mathcal{I}^{\Q}}
\newcommand{\merge}{\operatorname{merge}}
\newcommand{\bipart}{\operatorname{bipart}}
\newcommand{\partn}{\operatorname{part}}
\newcommand{\Pd}{\mathcal{P}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\Fth}{F^{\theta}}
\newcommand{\Flo}{F_{\theta}}
\newcommand{\Fw}{F_{w_\theta}}
\newcommand{\wt}{w_\theta}
\newcommand{\wP}{w^{p}}
\newcommand{\Sc}{\mathcal{S}}
\newcommand{\Xn}{\mathcal{X}}
\newcommand{\Kfam}{\mathsf{K}}
\newcommand{\Epairs}{\mathcal{E}}
\newcommand{\DC}[1]{\Delta_{\C}(#1)}
\newcommand{\DQ}[1]{\Delta_{\Q}(#1)}
\newcommand{\DM}[1]{\Delta_{M}(#1)}
\newcommand{\Bmax}{\cB_{4}^{\max}}
\newcommand{\Bbr}{\cB_{\mathrm{br}}}
\newcommand{\BX}{\cB_{X}}
\newcommand{\Bmin}{\cB_{\mathrm{ch}}}
\newcommand{\Wire}[2]{\unit{#2}_{#1}}
\newcommand{\lname}[1]{{\ttfamily\let\lnameus\_\def\_{\lnameus\allowbreak}#1}}
\newcommand{\hgt}{\operatorname{ht}}
\DeclareMathOperator{\rank}{rk}

\DeclareMathOperator{\Span}{span}
\input{figures/figstyle}

\begin{document}
\title{Modular points in the asymptotic spectrum of rational tensors}
\author{Tokuhiro Eto\thanks{INSA Lyon, Universit\'{e} Claude Bernard Lyon 1, CNRS, Centrale Lyon, Universit\'{e} Jean Monnet, ICJ UMR5208, 69622 Villeurbanne, France. \textit{Email:} \texttt{eto@math.univ-lyon1.fr}}}
\date{}
\maketitle

\begin{abstract}
We study modular spectral points of rational tensors, that is, points of the asymptotic spectrum that are monotone under the two-error relaxation of asymptotic restriction arising in arithmetic tensor geometry. We prove that a laminar upper quantum functional of Christandl, Vrana and Zuiddam is modular whenever the family of cuts supporting its weight has at most one internal cut, relative to its coarsest common refinement. In particular, every laminar upper quantum functional on four-leg tensors is modular. The proof rests on an arithmetic covering lemma for weighted geometric means of flattening ranks. We also construct an explicit pair of integral four-leg tensors that is separated by a laminar quantum functional but not by the previously known comparison family of flattening ranks, grouped singleton quantum functionals and points of modular flats.
\end{abstract}

\PaperSubjclass{Primary 15A69; Secondary 68Q17, 20C30, 11J68}
\PaperKeywords{asymptotic spectrum of tensors, quantum functionals, laminar families, arithmetic tensor geometry, modular preorder, flattening rank}

\input{sections/sec1_intro}
\input{sections/sec2_tensors}
\input{sections/sec3_spectra}
\input{sections/sec4_quantum_functionals}
\input{sections/sec5_laminar}
\input{sections/sec6_internal_cuts}

\input{sections/sec7_main}
\input{sections/sec8_separation}
\input{sections/sec9_scope}

\bibliographystyle{amsplain-doi}
{\raggedright
\bibliography{refs}\par}

\end{document}

%% file: preambleM.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,array,tabularx,multirow}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,backgrounds,shapes.geometric,cd}
\usepackage{needspace}
\usepackage{float}
\usepackage{caption}
\usepackage[noadjust]{cite}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{0,72,186}
\definecolor{ink}{RGB}{40,40,40}
\definecolor{tealblue}{RGB}{0,110,140}
\definecolor{rust}{RGB}{180,80,30}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\crefname{section}{Section}{Sections}\Crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}\Crefname{subsection}{Section}{Sections}
\crefname{subsubsection}{Section}{Sections}\Crefname{subsubsection}{Section}{Sections}
\crefformat{equation}{#2(#1)#3}\Crefformat{equation}{#2(#1)#3}
\setlist{itemsep=3pt plus 1pt,topsep=6pt plus 2pt}
\newtheoremstyle{mplain}{11pt plus 3pt minus 2pt}{11pt plus 3pt minus 2pt}{\itshape}{}{\bfseries}{.}{ }{}
\newtheoremstyle{mdefinition}{11pt plus 3pt minus 2pt}{11pt plus 3pt minus 2pt}{\normalfont}{}{\bfseries}{.}{ }{}
\newtheoremstyle{mremark}{11pt plus 3pt minus 2pt}{11pt plus 3pt minus 2pt}{\normalfont}{}{\itshape}{.}{ }{}
\makeatletter
\renewenvironment{proof}[1][\proofname]{\par\pushQED{\qed}\normalfont
  \topsep9\p@\@plus3\p@\@minus2\p@\relax\trivlist
  \item[\hskip\labelsep\itshape#1\@addpunct{.}]\ignorespaces}{\popQED\endtrivlist\@endpefalse}
\makeatother

\theoremstyle{mplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{mdefinition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{mremark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{mplain}
\newtheorem{mainthm}{Theorem}
\newtheorem{maincor}[mainthm]{Corollary}
\crefname{mainthm}{Theorem}{Theorems}\crefname{maincor}{Corollary}{Corollaries}
\newtheorem*{itkquestion}{Question~4.13 of \cite{Eto-ITK}}
\theoremstyle{mplain}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}

\input{itk_macros}

\newcommand{\PaperSubjclass}[1]{\par\medskip\noindent{\small\textbf{2020 Mathematics Subject Classification.} #1.\par}}
\newcommand{\PaperKeywords}[1]{\par\smallskip\noindent{\small\textbf{Key words and phrases.} #1.\par}}

%% file: itk_macros.tex
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\unit}[1]{\langle #1\rangle}

\newcommand{\Spec}{\Delta}

\newcommand{\restr}{\le}

\newcommand{\asym}{\lesssim}
\newcommand{\pM}{\preceq_{M}}

\newcommand{\house}[1]{\setbox0=\hbox{$#1$}\mathord{\vrule height\dimexpr\ht0+1.6pt\relax depth\dp0 width0.4pt
  \vbox{\hrule height0.4pt\kern1.2pt\hbox{\kern1pt\copy0\kern1pt}}\vrule height\dimexpr\ht0+1.6pt\relax depth\dp0 width0.4pt}}

%% file: figures/figstyle.tex
\ifdefined\FigStyleLoaded\else\def\FigStyleLoaded{}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,decorations.pathmorphing,fit,backgrounds}
\providecolor{ink}{RGB}{40,40,40}
\definecolor{fgA}{RGB}{0,95,120}
\definecolor{fgB}{RGB}{190,100,40}
\colorlet{fgG}{black!45}
\colorlet{fgFill}{black!7}
\tikzset{
  fg/.style={font=\footnotesize, >={Stealth[length=2mm]}, line cap=round,
    execute at begin node={\thickmuskip=5mu\medmuskip=4mu\hyphenpenalty=10000\exhyphenpenalty=10000\relax}},
  fg leg/.style={circle, fill=ink, draw=ink, inner sep=0pt, minimum size=4.6pt},
  fg site/.style={circle, fill=white, draw=ink, inner sep=0pt, minimum size=5pt},
  fg ghost/.style={draw=fgG, very thin},
  fg eprA/.style={fgA, line width=1.6pt},
  fg eprB/.style={fgB, line width=1.6pt},
  fg aux/.style={fgG, line width=1.6pt},
  fg proved/.style={->, draw=ink, semithick},
  fg cite/.style={->, draw=ink, semithick, dotted},
  fg cond/.style={fg cite},
  fg interp/.style={-, draw=fgG, semithick, decorate, decoration={snake, amplitude=0.55mm, segment length=2.2mm}},
  fg open/.style={->, draw=fgB, semithick, dashed},
  fg eq/.style={draw=ink, double, double distance=1.6pt, semithick},
  fg eqcond/.style={draw=ink, double, double distance=1.6pt, semithick, dotted},
  fg incl/.style={->, draw=ink, semithick},
  fg box/.style={draw=ink, rounded corners=2pt, align=center, inner sep=3pt, fill=white},
  fg cited/.style={fg box, fill=fgFill},
  fg question/.style={fg box, draw=fgB, dashed, text=ink},
  fg layer/.style={draw=fgG, rounded corners=4pt, inner sep=5pt},
  fg note/.style={font=\footnotesize, text=ink, align=center},
  fg small/.style={font=\footnotesize},
  fg panel/.style={font=\small\bfseries, anchor=north west, inner sep=0pt},
}
\fi
\ifdefined\lmbox\else
\colorlet{fgAl}{fgA!18}
\tikzset{
  lm leg/.style={circle, draw=ink, thin, fill=white, inner sep=0pt, minimum size=11pt, font=\footnotesize},
  lm in/.style={lm leg, fill=fgAl},
  lm cut/.style={draw=fgA, semithick, rounded corners=6pt},
  lm intcut/.style={draw=fgB, line width=1.6pt, rounded corners=7pt},
  lm second/.style={draw=fgB, semithick, dashed, rounded corners=7pt},
  lm part/.style={draw=fgG, fill=fgFill, thin, rounded corners=6pt},
  lm vert/.style={draw=ink, thin, fill=fgFill, rounded corners=5.5pt, inner xsep=3pt, inner ysep=0pt,
    minimum height=12pt, minimum width=12pt, font=\footnotesize},
  lm void/.style={fg leg, minimum size=3.6pt},
  lm edge/.style={draw=fgA, semithick},
  lm intedge/.style={draw=fgB, line width=1.6pt},
}
\def\lmu{1.1}
\def\lmcoords{\coordinate (A) at (0,\lmu); \coordinate (B) at (\lmu,\lmu);
  \coordinate (C) at (0,0); \coordinate (D) at (\lmu,0); \coordinate (E) at (\lmu+0.95,0.5*\lmu);}
\newcommand\lmbox[4]{\draw[#1] ($(#2)+(-#4,#4)$) rectangle ($(#3)+(#4,-#4)$);}
\newcommand\lmdiag[2]{\begin{scope}[shift={(0.5*\lmu,0.5*\lmu)},rotate=45]
  \draw[#1] (-0.7071*\lmu-#2,-#2) rectangle (0.7071*\lmu+#2,#2);\end{scope}}
\newcommand\lmtri[2]{\draw[#1] ($(A)+(-#2,#2)$) -- ($(B)+(#2,#2)$) -- ($(B)+(#2,-#2)$)
  -- ($(A)+(#2,-#2)$) -- ($(C)+(#2,-#2)$) -- ($(C)+(-#2,-#2)$) -- cycle;}
\newcommand\lmlegs[2]{\foreach \v in {#1} \node[#2] at (\v) {$\v$};}
\fi

%% file: sections/sec1_intro.tex
\section{Introduction}\label{sec:intro}

\subsection{Modular spectral points and Question 4.13}\label{sec:intro-modular}

For tensors $S,T$ on a finite set of legs, $S$ is a \emph{restriction} of $T$, written $S\restr T$, if $S$ is obtained from $T$ by applying one linear map to each leg, and an \emph{asymptotic restriction} of $T$, written $S\asym T$, if for every $n$ the power $S^{\otimes n}$ is a restriction of $2^{o(n)}$ copies of $T^{\otimes n}$.

Strassen \cite{Strassen-1988} showed that the relation $\asym$ is governed by a dual object, the \emph{asymptotic spectrum}: $S\asym T$ if and only if $\varphi(S)\le\varphi(T)$ for every \emph{spectral point} $\varphi$, that is, every functional on tensors that is monotone for restriction, additive for direct sums, multiplicative for tensor products and normalized at the unit tensor (\cref{sec:spectra}; for a survey see \cite{WZ-survey}). The flattening ranks, the ranks of the matrices obtained by grouping the legs into two sides, are the simplest spectral points, and for two legs they are the only ones.

Arithmetic tensor geometry \cite{OAI-ATG} compares rational tensors by a relaxation of asymptotic restriction whose errors are arithmetic. The relation $S\pM T$ of \cref{def:pM}, taken from \cite[Def.~4.1]{Eto-ITK}, means that $S^{\otimes n}$ is obtained from $2^{o(n)}$ copies of $T^{\otimes n}$ by local maps with dyadic entries of height $O(n)$, up to two errors:
a \emph{high} error whose entries are divisible by $2^{cn}$ and a \emph{low} error whose entries have absolute value at most $2^{-cn}$, for every precision rate $c$ and all large $n$.
Asymptotic restriction to a nonzero tensor implies $\pM$ \cite[Prop.~4.12]{Eto-ITK}.

A spectral point over $\Q$ that is monotone for $\pM$ is called \emph{modular} \cite[\S5.1]{OAI-ATG}; we write $\DM{V}\subseteq\DQ{V}$ for the set of modular points (\cref{def:modular}). Question~4.13 of \cite{Eto-ITK} asks whether $\pM$ is equal to $\asym$ on rational tensors with at least three legs. By Strassen's duality and the inclusion ${\asym}\subseteq{\pM}$ this is equivalent to asking whether every spectral point over $\Q$ is modular (\cref{lem:Q413}). The question is open in general; for three legs Gehring \cite{Gehring-Q47} answers it positively when all three flattening ranks of one of the two tensors are at most $2$, and when the target is a diagonal tensor and the supply has tight support.

\subsection{Known modular points}\label{sec:intro-known}

Previously known classes of modular spectral points include the following.
\begin{enumerate}[leftmargin=*]
\item The flattening ranks $R_b$, one for each bipartition $b$ of the legs \cite[Lemma~5.2]{OAI-ATG}, \cite[\texttt{flatten\_rank\_le}]{Gehring-RTR}.
\item The singleton quantum functionals of Christandl, Vrana and Zuiddam \cite[Cor.~3.31]{CVZ-2018}, which are modular by Gehring's monotonicity of the rational upper support rates \cite[\texttt{rational\_rate\_mono}]{Gehring-RTR} and the identification of the regularized support functionals with the quantum functionals \cite{CVZ-2018,SDW-2601}; and their compositions with the grouping of legs, which are again modular \cite[Lemma~5.2]{OAI-ATG}.
\item The points $R_y$ attached to modular flats placed at finitely many points $y$ of a Euclidean space, whose existence is Alp\"oge's theorem in the plane \cite[modules \texttt{P.M19771}, \texttt{P.M44547}]{ALP-LEAN}, \cite[Thm.~F.1 and the text following it]{Eto-ITK} and \cite[Thm.~5.8]{OAI-ATG} in every dimension.
\end{enumerate}
The classes overlap: a flattening rank is a grouped singleton functional, and $R_y$ is a flattening rank when $y$ takes two values \cite[Thm.~3.13]{Eto-ITK}. On four legs these points form the comparison family $\Kfam$ of \cref{def:K}.

\subsection{Laminar quantum functionals and main theorem}\label{sec:intro-main}

The spectral points studied here are indexed by a family $\cB$ of \emph{cuts} of the leg set $V$, a cut being an unordered partition of the legs into two nonempty sides, together with a probability distribution $\theta$ on $\cB$. The weighted geometric mean of the flattening ranks,
\[\wt:=\prod_{b\in\cB}R_b^{\theta(b)},\]
is multiplicative, monotone and normalized, but in general it is not additive and so not a spectral point.

When no two cuts of $\cB$ cross, i.e., when $\cB$ is \emph{laminar}, Christandl, Vrana and Zuiddam defined the \emph{upper quantum functional} $\Fth$ \cite[Def.~3.3, Thm.~3.5]{CVZ-2018} (the term laminar is from \cite{BCFLN-2604}), and Vrana and Zuiddam proved that $\Fth$ is a spectral point over $\C$, the largest one below $\wt$ \cite[Thm.~6.8]{VZ-2611}. For the family of the singleton cuts $\{i\}|V\setminus\{i\}$ this is the quantum functional of \cite{CVZ-2018}, and on three legs every laminar family is of this kind.

For four or more legs a laminar family may contain cuts with two or more legs on each side, and the quantum functionals indexed by such families were not known to be modular in general.

The hypothesis of the main theorem concerns the \emph{coarsest common refinement} $p(\cB)$ of $\cB$, the partition of the legs into the classes of legs that no cut of $\cB$ separates. A cut of $\cB$ is $p(\cB)$-singleton if one of its sides is a single part of $p(\cB)$; a cut of $\cB$ that is not $p(\cB)$-singleton is called an \emph{internal cut} of $\cB$ (\cref{def:internal}).

Whether a cut is internal depends on the family it belongs to and not on the cut alone.
For legs $A$, $B$, $C$, and $D$,
$AB|CD$ is not internal in $\{AB|CD,\,A|BCD\}$, since the side $CD$ is a part of the refinement $A|B|CD$.
Meanwhile, it is internal in $\{AB|CD,\,A|BCD,\,C|ABD\}$, where the refinement is $A|B|C|D$ (\cref{ex:threefamilies}).

\begin{mainthm}[Modularity; \cref{thm:M,cor:identification}]\label{thmA}
Let $\cB$ be a laminar family of cuts of a finite leg set $V$ and let $\theta$ be a probability distribution on $\cB$ whose support has at most one internal cut. Then the laminar upper quantum functional $\Fth$ is modular: for all rational $V$-tensors $S,T$,
\[S\pM T\ \Longrightarrow\ \Fth(S)\le\Fth(T).\]
\end{mainthm}

On four legs every laminar family has at most one internal cut (\cref{lem:fourlegs}).

\begin{maincor}[Four legs; \cref{cor:fourlegs}]\label{corB}
Let $|V|=4$. For every laminar family $\cB$ of cuts of $V$ and every probability distribution $\theta$ on $\cB$, the laminar upper quantum functional $\Fth$ is modular. In particular this holds for
\[\Bmax=\{A|BCD,\,B|ACD,\,C|ABD,\,D|ABC,\,AB|CD\}\]
and every weight on it.
\end{maincor}

If the support of $\theta$ has no internal cut, then $\Fth$ is a grouped singleton quantum functional, and conversely (\cref{prop:nointernal}); its modularity was known, and \cref{thmA} gives a proof that does not pass through support functionals. The new case is that of exactly one internal cut. \Cref{fig:classes} shows the inclusions between the classes of spectral points considered in this paper.

\input{figures/fig5_classes}

\subsection{The arithmetic covering lemma}\label{sec:intro-covering}

A spectral point is monotone for restriction, but a certificate of $S\pM T$ is not a restriction: it writes $S^{\otimes n}$ as a restriction of copies of $T^{\otimes n}$ plus the two errors, and the spectral properties give no bound for a sum with errors. The following inequality supplies it.

\begin{mainthm}[Arithmetic covering lemma; \cref{thm:K}]\label{thmC}
Let $|V|\ge2$, let $I\subseteq V$, and let $\theta_0\ge0$ and $\theta_i>0$ $(i\in I)$ have sum $1$; if $\theta_0>0$, let $S_0\subseteq V$ with $|S_0|\ge2$ and $|V\setminus S_0|\ge2$. For $V$-tensors $t\ne0$ put
\[w(t):=R_{S_0}(t)^{\theta_0}\prod_{i\in I}R_i(t)^{\theta_i},\]
without the first factor if $\theta_0=0$, and $w(0):=0$; here $R_{S_0}$ and $R_i$ are the flattening ranks at the cuts $S_0|V\setminus S_0$ and $\{i\}|V\setminus\{i\}$. Let $g\in\DC{V}$ satisfy $g\le w$ on all complex $V$-tensors, let $a\ne0$ be an integral $V$-tensor with $g(a)=w(a)$, and let $a_1,\dots,a_q$ be rational $V$-tensors. If $a\pM a_1\oplus\dots\oplus a_q$, then
\[w(a)\le\sum_{j=1}^qw(a_j).\]
\end{mainthm}

This is the two-error analogue of the \emph{goodness} condition for the restriction order from which Vrana and Zuiddam construct spectral points \cite[Def.~2.2]{VZ-2611}. In the application the legs are merged along the coarsest common refinement, $S_0$ is the internal cut, and $g$ is supplied by \cite[Prop.~5.1, Thm.~2.4]{VZ-2611}; the equality $g(a)=w(a)$ then holds for jointly irreducible $a$ (\cref{def:irr}).

If the inequality failed, a pigeonhole argument on the cube and the equality $g(a)=w(a)$ would produce, for large $n$, an integer test functional $\varphi$ of $\ell^1$-norm at most $2^{O(n)}$, with a constant depending on $a$ only, that annihilates the main part of the certificate and satisfies $\varphi(a^{\otimes n})\neq0$. Since this bound depends on $a$ only, $c$ can be fixed in advance so large that $|\varphi(a^{\otimes n})|<2^{cn}$ and the value of $\varphi$ on the low error is smaller than $1$ in absolute value. The high error contributes a multiple of $2^{cn}$, so the low error contributes an integer, which is $0$, and $\varphi(a^{\otimes n})$ is a nonzero multiple of $2^{cn}$, a contradiction.

\Cref{thmA} follows by decomposing powers into jointly irreducible pieces over $\Q$ and taking $n$-th roots (\cref{thm:transfer}).

\subsection{Separation}\label{sec:intro-separation}

The new modular points detect non-relations that the previously known comparison family does not. Let $\Kfam$ be the family of \cref{def:K}: the flattening ranks, the singleton quantum functionals and their grouped versions, and the points of planar and higher-dimensional modular flats, all on four legs.

\begin{mainthm}[A separating pair; \cref{thm:separation}]\label{thmD}
Let $\theta$ be the uniform weight on $\Bmax$. There are explicit integral $4$-tensors $S,T$, given in \cref{eq:pair}, with
\[\Fth(S)=33793,\qquad\Fth(T)=33792,\qquad\text{and}\quad f(S)<f(T)\ \text{ for every }f\in\Kfam.\]
Hence $S\not\pM T$ by \cref{corB}, and no point of $\Kfam$ detects this non-relation.
\end{mainthm}

That $S\not\asym T$ needs only the spectral property of $\Fth$; that $S\not\pM T$ uses its modularity.

\subsection{Organization}\label{sec:organisation}

\Cref{sec:tensors,sec:spectra,sec:qf,sec:laminar} recall tensors, the two asymptotic spectra, the quantum functionals and the construction of Vrana and Zuiddam. \Cref{sec:internal} treats internal cuts, \cref{sec:main} proves \cref{thmA,thmC,corB}, and \cref{sec:separation} proves \cref{thmD}. \Cref{sec:scope} discusses the hypothesis on internal cuts and the dependence on the literature.

%% file: figures/fig5_classes.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[fg, x=1cm, y=1cm]
  \node[fg box] (fr) at (0,0) {flattening\\ ranks};
  \node[fg box] (sg) at (0,1.9) {singleton\\ quantum functionals};
  \node[fg box] (gs) at (4.1,1.9) {grouped singleton\\ quantum functionals};
  \node[fg box, draw=fgA, line width=1.2pt] (lc) at (8.6,1.9) {laminar upper\\ quantum functionals,\\ at most one internal cut};
  \node[fg box] (la) at (8.6,3.9) {laminar upper\\ quantum functionals};
  \node[fg box] (mf) at (6.35,0) {points of\\ modular flats};
  \node[fg box] (dm) at (12.4,0) {$\DM{V}$};
  \node[fg box] (dq) at (12.4,3.9) {$\DQ{V}$};
  \draw[fg proved] (sg) -- (gs);
  \draw[fg proved] (fr) -- (gs);
  \draw[fg proved] (gs) -- (lc);
  \draw[fg proved] (lc) -- (la);
  \draw[fg proved] (la) -- (dq);
  \draw[fg proved] (dm) -- (dq);
  \draw[fg proved] (fr) -- (mf);
  \draw[fg proved] (mf) -- (dm);
  \draw[fg proved, draw=fgA, line width=1.6pt] (lc) -- node[below left, inner sep=2pt] {\cref{thmA}} (dm);
\end{tikzpicture}%
\caption{Inclusions between classes of spectral points on rational tensors with leg set $V$, $|V|\ge2$; an arrow points to the larger class. Quantum functionals are restricted to rational tensors (\cref{lem:res}). For $|V|=4$ the two laminar classes coincide.}
\label{fig:classes}
\end{figure}

%% file: sections/sec2_tensors.tex
\Needspace{10\baselineskip}
\section{Tensors, bipartitions and flattenings}\label{sec:tensors}

\subsection{Tensors and the operations on them}\label{sec:tensors-ops}

Throughout, $V$ is a finite set with $|V|\ge2$, whose elements are called \emph{legs} (or parties), and $F$ is a field; in this paper $F=\Q$ or $F=\C$. When $V=[k]=\{1,\dots,k\}$ we speak of $k$-tensors, and for $k=4$ and $k=5$ we name the legs $A,B,C,D$ and $A,\dots,E$.

\begin{definition}[Tensors]\label{def:tensor}
A \emph{$V$-tensor over $F$} is an element $t\in\bigotimes_{v\in V}F^{X_v}$, where $X_v$ is a finite set, the \emph{alphabet} of the leg $v$; we write $t(x)$ for the entry at $x=(x_v)_{v\in V}\in\prod_vX_v$ and $d_v(t):=|X_v|$. Tensors over $\Q$ and over $\C$ are called \emph{rational} and \emph{complex}; a rational tensor is \emph{integral} if all its entries lie in $\Z$. A rational tensor is regarded as a complex tensor with the same alphabets and entries (its complexification).
\end{definition}

\begin{definition}[Restriction]\label{def:restriction}
Let $s\in\bigotimes_vF^{X'_v}$ and $t\in\bigotimes_vF^{X_v}$. For matrices $A_v\in F^{X'_v\times X_v}$ the tensor $(\bigotimes_vA_v)t$ has entries
\[\sum_{x}\prod_vA_v(x'_v,x_v)\,t(x).\]
We write $s\restr_Ft$, and say that $s$ is a \emph{restriction} of $t$, if $s=(\bigotimes_vA_v)t$ for some matrices $A_v$ over $F$; if the $A_v$ may be taken integral we write $s\restr_\Z t$. If $s\restr_Ft\restr_Fs$ we write $s\cong t$.
\end{definition}

For rational tensors $s\restr_\Z t\Rightarrow s\restr_\Q t\Rightarrow s\restr_\C t$.

Let $s\in\bigotimes_vF^{X_v}$ and $t\in\bigotimes_vF^{Y_v}$. The \emph{direct sum} $s\oplus t$ has alphabets $X_v\sqcup Y_v$ and entries $s(x)$ at $x\in\prod_vX_v$, $t(y)$ at $y\in\prod_vY_v$, and $0$ at every other index; it is block diagonal on every leg.

The \emph{tensor product} (Kronecker product) $s\otimes t$ is again a $V$-tensor: its alphabets are $X_v\times Y_v$ and
\[(s\otimes t)\big((x_v,y_v)_{v}\big)=s(x)\,t(y).\]
We write $t^{\otimes n}$ for the $n$-th power, a $V$-tensor with alphabets $X_v^n$.

For an integer $r\ge1$ the \emph{unit tensor} $\unit r$ has all alphabets equal to $[r]$ and entries $\unit r(x)=1$ if $x_v$ is the same for all $v$ and $0$ otherwise; $\unit r$ is the direct sum of $r$ copies of $\unit1$, $\unit r\otimes\unit{r'}\cong\unit{rr'}$, and $\unit r\otimes t$ is, up to the order of the alphabets, the direct sum of $r$ copies of $t$.

Restriction is compatible with $\oplus$ and $\otimes$: if $s\restr_Fs'$ and $t\restr_Ft'$ then $s\oplus t\restr_Fs'\oplus t'$ and $s\otimes t\restr_Fs'\otimes t'$.

\begin{lemma}[A sum in one space is a restriction of the direct sum {\cite[proof of Lemma~3.4]{VZ-2611}}]\label{lem:sum-dsum}
If $t_1,\dots,t_r$ lie in the same space $\bigotimes_vF^{X_v}$ and $\sigma_v\colon(F^{X_v})^{\oplus r}\to F^{X_v}$ is the $\{0,1\}$-matrix adding the blocks, then
\[\sum_it_i=(\bigotimes_v\sigma_v)(\bigoplus_it_i).\]
Thus $\sum_it_i\restr_\Z\bigoplus_it_i$.
\end{lemma}

\begin{proof}
The entry of $(\bigotimes_v\sigma_v)(\bigoplus_it_i)$ at $x$ is the sum of the entries of $\bigoplus_it_i$ at the indices $((i_v,x_v))_v$, and only the indices with all $i_v$ equal carry nonzero entries; these contribute $\sum_it_i(x)$.
\end{proof}

\subsection{Bipartitions of the leg set}\label{sec:cuts}

\begin{definition}[Cuts]\label{def:cut}
A \emph{bipartition}, or \emph{cut}, of $V$ is an unordered pair $b=\{S,V\setminus S\}$ with $\emptyset\ne S\subsetneq V$; we also write $S|V\setminus S$, for instance $AB|CD$. The set of cuts of $V$ is $\bipart(V)$, and $|\bipart(V)|=2^{|V|-1}-1$. A cut is \emph{singleton} if one of its sides consists of a single leg $i$; we then write $i|\mathrm{rest}$. A cut both of whose sides have at least two legs is \emph{non-singleton}.

We fix a \emph{reference leg} $r\in V$, the last leg $k$ when $V=[k]$ \cite[\S6.1]{VZ-2611}, and let $S_b$ denote the side of $b$ that does not contain $r$, so that $b=\{S_b,V\setminus S_b\}$.
\end{definition}

\begin{example}[The seven cuts of four legs]\label{ex:sevencuts}
For $V=\{A,B,C,D\}$ there are $2^3-1=7$ cuts (\cref{fig:cuts}): the four singleton cuts $A|BCD$, $B|ACD$, $C|ABD$, $D|ABC$, and the three non-singleton cuts $AB|CD$, $AC|BD$, $AD|BC$. With the reference leg $D$ one has $S_{A|BCD}=\{A\}$, $S_{D|ABC}=\{A,B,C\}$ and $S_{AB|CD}=\{A,B\}$. For $|V|=2$ the only cut is $A|B$, which is singleton on both sides; for $|V|=3$ every cut is singleton.
\end{example}

\input{figures/fig1_cuts}

\subsection{Flattenings}\label{sec:flattenings}

\begin{definition}[Flattening, flattening rank, support]\label{def:flattening}
Let $t\in\bigotimes_vF^{X_v}$ and $\emptyset\ne S\subsetneq V$. The \emph{$S$-flattening} of $t$ is the matrix with row index set $\prod_{v\in S}X_v$, column index set $\prod_{v\in V\setminus S}X_v$ and the entries of $t$. Its rank is the \emph{flattening rank} $R_S(t)$. The $(V\setminus S)$-flattening is the transpose of the $S$-flattening, so $R_S=R_{V\setminus S}$, and for a cut $b=\{S,V\setminus S\}$ we write $R_b:=R_S$. For a singleton cut $i|\mathrm{rest}$ we write $R_i$. The \emph{support} $\supp_S(t)\subseteq\bigotimes_{v\in S}F^{X_v}$ is the column space of the $S$-flattening.
\end{definition}

\begin{lemma}[Flattening ranks]\label{lem:flattening}
Let $b=\{S,V\setminus S\}\in\bipart(V)$ and let $s,t$ be $V$-tensors over $F$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R_b(t)$ does not change when a rational $t$ is regarded as a complex tensor.
\item $R_b(s\otimes t)=R_b(s)R_b(t)$, $R_b(s\oplus t)=R_b(s)+R_b(t)$ and $R_b(\unit r)=r$.
\item If $s\restr_Ft$, then $R_b(s)\le R_b(t)$.
\item $\dim\supp_S(t)=R_S(t)$ and $\supp_S(s\otimes t)=\supp_S(s)\otimes\supp_S(t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is the invariance of matrix rank under field extension. Under the identification of the row and column index sets, the $S$-flattening of $s\otimes t$ is the Kronecker product of the $S$-flattenings of $s$ and $t$, that of $s\oplus t$ is their block diagonal sum after a permutation of rows and columns, and that of $\unit r$ is a permutation of an $r\times r$ identity matrix; this gives (ii) and (iv). If $s=(\bigotimes_vA_v)t$, the $S$-flattening of $s$ is
\[\left(\bigotimes_{v\in S}A_v\right)\,M\,\left(\bigotimes_{v\notin S}A_v\right)^{\top},\]
where $M$ is that of $t$ and $\top$ denotes the transpose; this gives (iii).
\end{proof}

\begin{definition}[Weights and the geometric mean of the flattening ranks]\label{def:weight}
For a finite set $X$ let $\Pd(X)$ be the set of probability distributions on $X$, and for $\theta\in\Pd(X)$ let $\supp\theta:=\{x\in X\mid \theta(x)>0\}$. For a family $\cB\subseteq\bipart(V)$ of cuts and $\theta\in\Pd(\cB)$, the \emph{weighted geometric mean} of the flattening ranks is the function on $V$-tensors
\[\wt(t):=\prod_{b\in\cB}R_b(t)^{\theta(b)}\quad(t\ne0),\qquad\wt(0):=0 .\]
A leg $i\in V$ is identified with the singleton cut $i|\mathrm{rest}$, so that a $\theta\in\Pd(V)$ is a weight on the singleton cuts (for $|V|=2$ the two legs give the same cut, and their weights add).
\end{definition}

By \cref{lem:flattening}, $\wt$ is multiplicative, monotone for $\restr_\C$, does not depend on the field, and satisfies $\wt(\unit r)=r$; it depends only on the restriction of $\theta$ to $\supp\theta$. In general it is not additive (\cref{rem:w-not-spectral}).

\subsection{Grouping of legs}\label{sec:grouping}

Let $\partn(V)$ be the set of set partitions of $V$. For $p\in\partn(V)$ with $|p|\ge2$, a \emph{$p$-tensor} is a tensor whose legs are the parts of $p$.

\begin{definition}[Merging]\label{def:merge}
Let $p\in\partn(V)$ with $|p|\ge2$ and let $t\in\bigotimes_{v\in V}F^{X_v}$. The $p$-tensor $\merge_pt$ has, for each part $P\in p$, the alphabet $X_P:=\prod_{v\in P}X_v$, and the same entries as $t$:
\[(\merge_pt)\big((x_P)_{P\in p}\big)=t(x),\]
where $x_P=(x_v)_{v\in P}$ \cite[\S6.3]{VZ-2611}.
\end{definition}

If $s=(\bigotimes_vA_v)t$, then
\[\merge_ps=\left(\bigotimes_{P\in p}\bigotimes_{v\in P}A_v\right)\merge_pt,\]
so $s\restr_Ft$ implies $\merge_ps\restr_F\merge_pt$, with integral maps if the $A_v$ are integral.

One has $\merge_p(s\otimes t)\cong\merge_ps\otimes\merge_pt$ and $\merge_p(s^{\otimes n})=(\merge_ps)^{\otimes n}$ after reordering the alphabets, and $\merge_p(s\oplus t)\cong\merge_ps\oplus\merge_pt$, since $\merge_p(s\oplus t)$ vanishes outside $\prod_P\big(\prod_{v\in P}X_v\sqcup\prod_{v\in P}Y_v\big)$, inside which it is $\merge_ps\oplus\merge_pt$; all these isomorphisms are realized by integral $\{0,1\}$-matrices.

If both sides of a cut $b=\{S,V\setminus S\}$ are unions of parts of $p$, then
\[b^p:=\left\{\left\{P\in p\biggm| P\subseteq S\right\},\left\{P\in p\biggm| P\subseteq V\setminus S\right\}\right\}\]
is a cut of $p$, and
\[R_b(t)=R^p_{b^p}(\merge_pt),\]
where $R^p$ denotes a flattening rank of $p$-tensors: the two flattenings are the same matrix.

%% file: figures/fig1_cuts.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fg]
  \newcommand\lmPan[6]{%
    \begin{scope}[xshift=#1cm]\lmcoords #2\lmlegs{#3}{lm in}\lmlegs{#4}{lm leg}
      \node[fg note] at (0.5*\lmu,-0.85) {$#5$};
      \node[fg note] at (0.5*\lmu,-1.3) {$#6$};\end{scope}}
  \lmPan{0}{\lmbox{lm cut}{A}{A}{0.31}}{A}{B,C,D}{A|BCD}{d_A\times d_Bd_Cd_D}
  \lmPan{3.6}{\lmbox{lm cut}{B}{B}{0.31}}{B}{A,C,D}{B|ACD}{d_B\times d_Ad_Cd_D}
  \lmPan{7.2}{\lmbox{lm cut}{C}{C}{0.31}}{C}{A,B,D}{C|ABD}{d_C\times d_Ad_Bd_D}
  \lmPan{10.8}{\lmtri{lm cut}{0.31}}{A,B,C}{D}{D|ABC}{d_Ad_Bd_C\times d_D}
  \draw[draw=ink,decorate,decoration={brace,amplitude=4pt}] (-0.35,1.75) -- node[above=5pt] {singleton cuts} (12.25,1.75);
  \begin{scope}[yshift=-4.4cm]
    \lmPan{1.8}{\lmbox{lm cut}{A}{B}{0.31}}{A,B}{C,D}{AB|CD}{d_Ad_B\times d_Cd_D}
    \lmPan{5.4}{\lmbox{lm cut}{A}{C}{0.31}}{A,C}{B,D}{AC|BD}{d_Ad_C\times d_Bd_D}
    \lmPan{9.0}{\lmdiag{lm cut}{0.31}}{B,C}{A,D}{AD|BC}{d_Bd_C\times d_Ad_D}
    \draw[draw=ink,decorate,decoration={brace,amplitude=4pt}] (1.45,1.75) -- node[above=5pt] {non-singleton cuts} (10.45,1.75);
  \end{scope}
\end{tikzpicture}%
\caption{The seven bipartitions of the set of legs $\{A,B,C,D\}$. A cut is drawn as a closed curve around its side not containing $D$; it is a partition of the set of legs and involves no tensor. Below each cut is the format of the corresponding flattening of a tensor of format $d_A\times d_B\times d_C\times d_D$. Four cuts are singleton cuts and three are not.}
\label{fig:cuts}
\end{figure}

%% file: sections/sec3_spectra.tex
\section{Asymptotic spectra and modularity}\label{sec:spectra}

\subsection{Strassen's asymptotic spectrum over \texorpdfstring{$\Q$}{Q} and over \texorpdfstring{$\C$}{C}}\label{sec:strassen}

\begin{definition}[Asymptotic restriction {\cite[Def.~2.7]{Eto-ITK}}]\label{def:asym}
Let $s,t$ be $V$-tensors over $F$. Then $s\asym t$ if there are integers $r_n\ge1$ with $r_n=2^{o(n)}$ and $s^{\otimes n}\restr_F\unit{r_n}\otimes t^{\otimes n}$ for all $n\ge1$.
\end{definition}

For rational tensors this is Strassen's definition over $\Q$ \cite{Strassen-1988}; we write $\asym$ over $\Q$ unless stated otherwise.

\begin{definition}[Spectral points {\cite[Def.~2.8]{Eto-ITK}}, {\cite[\S2]{VZ-2611}}]\label{def:spec}
A \emph{spectral point} on $V$ over $F$ is a map $\varphi$ from the $V$-tensors over $F$, with arbitrary alphabets, to $\R_{\ge0}$ such that, for all $V$-tensors $s,t$ over $F$ and all integers $r\ge1$,
\begin{center}
\renewcommand{\arraystretch}{1.45}
\begin{tabularx}{\textwidth}{@{\hspace{3em}}>{$\displaystyle}X<{$}l@{\hspace{3em}}}
s\restr_Ft\ \Longrightarrow\ \varphi(s)\le\varphi(t), & (monotonicity)\\
\varphi(s\oplus t)=\varphi(s)+\varphi(t), & (additivity)\\
\varphi(s\otimes t)=\varphi(s)\,\varphi(t), & (multiplicativity)\\
\varphi(\unit r)=r. & (normalization)
\end{tabularx}
\end{center}
The set of spectral points is the \emph{asymptotic spectrum} $\DQ V$ for $F=\Q$ and $\DC V$ for $F=\C$.
\end{definition}

A spectral point is constant on $\cong$-classes, so $\DC V$ is the asymptotic spectrum $\Spec(\Sc_{\C,V})$ of the semiring $\Sc_{\C,V}$ of $\cong$-classes of complex $V$-tensors in the sense of \cite[\S2]{VZ-2611}, whose normalization $\varphi(\unit1)=1$ gives $\varphi(\unit r)=r$ by additivity.

A spectral point satisfies $\varphi(0)=0$ and $\varphi(t)\ge1$ for $t\ne0$, since then $\unit1\restr_Ft$. It is monotone for $\asym$: $s\asym t$ gives $\varphi(s)^n\le r_n\varphi(t)^n$, and $r_n^{1/n}\to1$.

By \cref{lem:flattening}(ii),(iii) every flattening rank $R_b$ lies in $\DQ V$ and in $\DC V$. For $|V|=2$ the flattening rank is the only spectral point, since every nonzero matrix $t$ satisfies $t\cong\unit{R_b(t)}$ \cite[Ex.~2.9]{Eto-ITK}; for $|V|\ge3$ neither spectrum is known explicitly.

\begin{theorem}[Strassen's duality theorem {\cite{Strassen-1988}}, {\cite[Thm.~2.10]{Eto-ITK}}]\label{thm:strassen}
For rational $V$-tensors $s,t$ one has $s\asym t$ if and only if $\varphi(s)\le\varphi(t)$ for every $\varphi\in\DQ V$.
\end{theorem}

The quantum functionals of \cref{sec:qf} and the points constructed by Vrana and Zuiddam are elements of $\DC V$, whereas the arithmetic preorder below is defined on rational tensors. The two spectra are related by restriction.

\begin{lemma}[Restriction to rational tensors]\label{lem:res}
For $\varphi\in\DC V$ let $\res\varphi$ be its restriction to rational $V$-tensors. Then $\res\varphi\in\DQ V$, and $\res\colon\DC V\to\DQ V$.
\end{lemma}

\begin{proof}
Complexification commutes with $\oplus$ and $\otimes$ and fixes $\unit r$, and $s\restr_\Q t$ implies $s\restr_\C t$.
\end{proof}

\subsection{The two-error preorder}\label{sec:pM}

\begin{definition}[Height {\cite[\S5.1]{OAI-ATG}}]\label{def:height}
A dyadic number $a\in\Z[1/2]$ has \emph{height at most $h$}, written $\hgt(a)\le h$, if its reduced denominator and $|a|$ are both at most $2^h$.
\end{definition}

A product of numbers of heights at most $H_1,H_2$ has height at most $H_1+H_2$, and a sum of $P$ numbers of height at most $H$ has height at most $H+\log_2P$.

\begin{definition}[Two-error preorder {\cite[\S5.1]{OAI-ATG}}, read as in {\cite[Def.~4.1]{Eto-ITK}}]\label{def:pM}
Let $S\in\bigotimes_v\Q^{X_v}$ and $T\in\bigotimes_v\Q^{Y_v}$ be rational $V$-tensors. Then $S\pM T$ if for every real $\varepsilon>0$ and every integer $c\ge1$ there are $K,N\in\N$ such that for every $n\ge N$ there are an integer $0\le\mu\le2^{\varepsilon n}$ (written $m$ in \cite{Eto-ITK}), matrices $M_v\in\Z[1/2]^{X_v^n\times([\mu]\times Y_v^n)}$ all of whose entries have height at most $Kn$, and tensors $G_n,L_n\in\bigotimes_v\Q^{X_v^n}$ with
\begin{equation}\label{eq:pM}
S^{\otimes n}=\left(\bigotimes_vM_v\right)\big(\unit\mu\otimes T^{\otimes n}\big)+G_n+L_n,\quad G_n(x)\in2^{cn}\Z,\quad|L_n(x)|\le2^{-cn}\quad\text{for all }x.
\end{equation}
\end{definition}

Here $\unit0\otimes T:=0$. The quantifier order is $\forall\varepsilon\,\forall c\,\exists K,N\,\forall n\ge N$. The tensor $G_n$ is the \emph{high} (congruence) error and $L_n$ the \emph{low} (real) error.

By the identity \cite[(E1) in \S4.3]{Eto-ITK} the main part of \eqref{eq:pM} equals
\[\sum_{\ell<\mu}(\bigotimes_vM_{\ell,v})T^{\otimes n}\]
with $M_{\ell,v}:=M_v(\,\cdot\,,(\ell,\cdot\,))$, and conversely every such sum is a main part.

We call $(\mu,(M_v),G_n,L_n)$ a \emph{certificate} at $(\varepsilon,c)$ for the exponent $n$.

For $T\ne0$, $S\asym T$ implies $S\pM T$ \cite[Prop.~4.12]{Eto-ITK}. This implication needs the errors already for scalars \cite[\S4.1]{Eto-ITK}: if $T$ is the unit tensor $\unit1$ multiplied by the scalar $3$, then $\unit1\restr T$ over $\Q$, but $3^{-n}\notin\Z[1/2]$ for $n\ge1$, so in every certificate of $\unit1\pM T$ at least one of the two errors is nonzero.

\subsection{Modular spectral points and Question 4.13}\label{sec:modular}

\begin{definition}[Modular spectral points {\cite[\S5.1]{OAI-ATG}}]\label{def:modular}
A spectral point $\varphi\in\DQ V$ is \emph{modular} if $S\pM T$ implies $\varphi(S)\le\varphi(T)$ for all rational $V$-tensors $S,T$. The set of modular spectral points is the \emph{modular spectrum} $\DM V\subseteq\DQ V$.
\end{definition}

A point $\varphi\in\DC V$ is called modular if $\res\varphi\in\DM V$. A duality for $\pM$ in terms of the modular spectral points is proved in \cite[Lemma~5.3]{OAI-ATG}; it is not used below.

\begin{itkquestion}
On rational tensors with at least three legs, is $\pM$ equal to $\asym$?
\end{itkquestion}

\begin{lemma}[Question~4.13 in terms of the modular spectrum]\label{lem:Q413}
For a leg set $V$, the relations $\pM$ and $\asym$ coincide on rational $V$-tensors if and only if $\DM V=\DQ V$.
\end{lemma}

\begin{proof}
If the relations coincide, every $\varphi\in\DQ V$ is monotone for $\pM$, because it is monotone for $\asym$. Conversely, let $\DM V=\DQ V$ and $S\pM T$. Then $\varphi(S)\le\varphi(T)$ for every $\varphi\in\DQ V$, so $S\asym T$ by \cref{thm:strassen}.

The inclusion of $\asym$ in $\pM$ is \cite[Prop.~4.12]{Eto-ITK} for $T\ne0$; if $T=0$, then $S\asym0$ forces $S=0$, and $0\pM0$ holds with $\mu=0$ and $G_n=L_n=0$.
\end{proof}

For $|V|=2$ the two relations coincide \cite[after Question~4.13]{Eto-ITK}.

\subsection{Three properties of \texorpdfstring{$\pM$}{the two-error preorder}}\label{sec:pM-props}

\begin{lemma}[Three properties of $\pM$]\label{lem:pM-elementary}
Let $S,T$ be rational $V$-tensors with $S\pM T$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Powers)} $S^{\otimes n}\pM T^{\otimes n}$ for every $n\ge1$, as $V$-tensors with alphabets $X_v^n$, $Y_v^n$.
\item \textup{(Integral restrictions)} If $A_v\in\Z^{X'_v\times X_v}$, $C_v\in\Z^{Y_v\times Y'_v}$, $S'=(\bigotimes_vA_v)S$ and $T=(\bigotimes_vC_v)T'$, then $S'\pM T'$. In particular $DS\pM T$ for every $D\in\Z\setminus\{0\}$.
\item \textup{(Merging)} If $p$ is a set partition of $V$ with $|p|\ge2$, then $\merge_pS\pM\merge_pT$ as $p$-tensors.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Given $(\varepsilon,c)$, apply $S\pM T$ at $(\varepsilon/n,c)$ and obtain $K,N$. For $n'\ge\lceil N/n\rceil$ we have $nn'\ge N$, so
\[S^{\otimes nn'}=\left(\bigotimes M_v\right)\big(\unit\mu\otimes T^{\otimes nn'}\big)+G+L\]
with $\mu\le2^{(\varepsilon/n)nn'}=2^{\varepsilon n'}$, heights at most $Knn'=(Kn)n'$, $G\in2^{cnn'}\Z\subseteq2^{cn'}\Z$ and $|L|\le2^{-cnn'}\le2^{-cn'}$.

Reading $(X_v^n)^{n'}=X_v^{nn'}$ and $\unit\mu\otimes T^{\otimes nn'}=\unit\mu\otimes(T^{\otimes n})^{\otimes n'}$, this is a certificate for $S^{\otimes n}\pM T^{\otimes n}$ at $(\varepsilon,c)$ with $K'=Kn$ and $N'=\lceil N/n\rceil$.

(ii) Put $\alpha:=\max_v\max(1,\|A_v\|_\infty|X_v|)$ and $\gamma:=\max_v\max(1,\|C_v\|_\infty|Y_v|)$. Given $(\varepsilon,c)$ let $c_1:=c+\lceil|V|\log_2\alpha\rceil$ and apply $S\pM T$ at $(\varepsilon,c_1)$, obtaining $K_1,N_1$. For $n\ge N_1$ write $S^{\otimes n}=\sum_\ell(\bigotimes_vM_{\ell,v})T^{\otimes n}+G+L$, substitute $T^{\otimes n}=(\bigotimes_vC_v^{\otimes n})T'^{\otimes n}$ and apply $\bigotimes_vA_v^{\otimes n}$:
\[S'^{\otimes n}=\sum_\ell\left(\bigotimes_vA_v^{\otimes n}M_{\ell,v}C_v^{\otimes n}\right)T'^{\otimes n}+\left(\bigotimes_vA_v^{\otimes n}\right)G+\left(\bigotimes_vA_v^{\otimes n}\right)L.\]
Since the $A_v$ are integral, $(\bigotimes A_v^{\otimes n})G\in2^{c_1n}\Z\subseteq2^{cn}\Z$, and $|(\bigotimes A_v^{\otimes n})L|\le\alpha^{|V|n}2^{-c_1n}\le2^{-cn}$.

The entries of $A_v^{\otimes n}M_{\ell,v}C_v^{\otimes n}$ have denominators at most $2^{K_1n}$ and absolute values at most
\[|X_v|^n|Y_v|^n\|A_v\|^n\|C_v\|^n2^{K_1n},\]
hence height at most $Kn$ with $K:=K_1+\lceil\log_2(\alpha\gamma)\rceil$. The copy number is unchanged, and (E1) returns the sum to the form \eqref{eq:pM}.

(iii) From a certificate $(\mu,(M_v),G,L)$ define, for each part $P$ of $p$, the matrix $N_P\in\Z[1/2]^{(\prod_{v\in P}X_v^n)\times([\mu]\times\prod_{v\in P}Y_v^n)}$ by
\[N_P(x_P,(\ell,y_P)):=\prod_{v\in P}M_v(x_v,(\ell,y_v)).\]
Then
\[\left(\bigotimes_PN_P\right)\big(\unit\mu\otimes(\merge_pT)^{\otimes n}\big)(x)=\sum_\ell\sum_y\prod_vM_v(x_v,(\ell,y_v))T^{\otimes n}(y)\]
is the main part, $\merge_p(S^{\otimes n})=(\merge_pS)^{\otimes n}$, and $\merge_pG$, $\merge_pL$ are the same arrays with re-indexed entries. The height of $N_P$ is at most $|P|Kn\le|V|Kn$.
\end{proof}

%% file: sections/sec4_quantum_functionals.tex
\section{Quantum functionals}\label{sec:qf}

This section recalls the quantum functionals of Christandl, Vrana and Zuiddam \cite{CVZ-2018}. Numbers in \cite{CVZ-2018} follow the arXiv version 1709.07851v3; those in \cite{BCFLN-2604} follow 2604.18283v2 and those in \cite{VZ-2611} follow 2611.34664v1. Logarithms are to base $2$, and $h(x):=-x\log x-(1-x)\log(1-x)$ is the binary entropy. The functionals are defined on complex tensors, and the spectrality theorems below are statements about $\DC V$; on rational tensors they are evaluated through $\res$ (\cref{lem:res}).

\subsection{States, marginals and entropy}\label{sec:qf-states}

A \emph{state} on a finite-dimensional Hilbert space $\mathcal H$ is a positive semidefinite operator $\rho$ on $\mathcal H$ with $\operatorname{Tr}\rho=1$. Its \emph{von Neumann entropy}
\[H(\rho):=-\operatorname{Tr}\rho\log\rho\]
is the Shannon entropy of its spectrum, and $0\le H(\rho)\le\log\rank\rho$, with equality on the right exactly when all nonzero eigenvalues of $\rho$ are equal.

\begin{definition}[State and marginals {\cite[\S3.2]{CVZ-2018}}]\label{def:state}
Let $t\ne0$ be a complex $V$-tensor and give each $\C^{X_v}$ its standard inner product. The \emph{state} of $t$ is the rank-one projector
\[\rho(t):=|t\rangle\langle t|/\langle t|t\rangle.\]
For $\emptyset\ne S\subsetneq V$ the \emph{marginal} $\rho_S(t)$ is the partial trace of $\rho(t)$ over the legs in $V\setminus S$.
\end{definition}

If $M_S$ is the $S$-flattening of $t$, then
\[\rho_S(t)=M_SM_S^*/\operatorname{Tr}(M_SM_S^*).\]
Thus the spectrum of $\rho_S(t)$ is the vector of squared singular values of $M_S$ normalized to sum $1$, and $\rank\rho_S(t)=R_S(t)$.

Since $M_SM_S^*$ and $M_S^*M_S$ have the same nonzero eigenvalues, $\rho_S(t)$ and $\rho_{V\setminus S}(t)$ have the same nonzero spectrum. Hence $H_b(t):=H(\rho_S(t))$ depends only on the cut $b=\{S,V\setminus S\}$, and
\begin{equation}\label{eq:entropy-rank}
H_b(t)\le\log R_b(t).
\end{equation}
Following \cite[Def.~3.15]{CVZ-2018}, for $\cB\subseteq\bipart(V)$ and $\theta\in\Pd(\cB)$ we define
\[H_\theta(t):=\sum_{b\in\cB}\theta(b)H_b(t).\]

\subsection{The lower quantum functional}\label{sec:qf-lower}

\begin{definition}[Lower quantum functional {\cite[Def.~3.16]{CVZ-2018}}]\label{def:lowerQF}
Let $\cB\subseteq\bipart(V)$ and $\theta\in\Pd(\cB)$. For a complex $V$-tensor $t\ne0$ put
\[E_\theta(t):=\sup\left\{H_\theta\left(\big(\textstyle\bigotimes_{v\in V}A_v\big)t\right)\biggm| A_v\in GL(\C^{X_v})\right\},\qquad\Flo(t):=2^{E_\theta(t)},\]
and $\Flo(0):=0$.
\end{definition}

The supremum does not depend on the choice of inner products \cite[Rem.~3.17]{CVZ-2018}.

\begin{proposition}[{\cite[Thm.~3.19]{CVZ-2018}}]\label{prop:lowerQF}
For every $\cB\subseteq\bipart(V)$, crossing or not (\cref{def:laminar}), and every $\theta\in\Pd(\cB)$, the lower functional $\Flo$ satisfies
\[\Flo(\unit r)=r,\qquad\Flo(s\oplus t)\ge\Flo(s)+\Flo(t)\qquad\text{and}\qquad\Flo(s\otimes t)\ge\Flo(s)\Flo(t),\]
and it is monotone under degeneration, hence under restriction. Moreover $\Flo\le\wt$.
\end{proposition}

The last inequality follows from \eqref{eq:entropy-rank}, since flattening ranks are invariant under local invertible maps.

\subsection{The upper quantum functional}\label{sec:qf-upper}

Let $\emptyset\ne S\subsetneq V$ and $V_S:=\bigotimes_{v\in S}\C^{X_v}$. The group $S_n$ permutes the $n$ factors of $V_S^{\otimes n}$, and $GL(V_S)$ acts diagonally.

By Schur--Weyl duality,
\[V_S^{\otimes n}\cong\bigoplus_{\lambda\vdash n}\mathbb S_\lambda(V_S)\otimes[\lambda],\]
where $[\lambda]$ is the irreducible $S_n$-module and $\mathbb S_\lambda(V_S)$ is the irreducible $GL(V_S)$-module. The latter is zero unless $\lambda$ has at most $\dim V_S$ rows.

Let $P^S_\lambda$ be the projector onto the summand of $\lambda$, acting on $(\bigotimes_{v\in V}\C^{X_v})^{\otimes n}$ through the legs in $S$. On symmetric tensors, and in particular on $t^{\otimes n}$, the projectors $P^S_\lambda$ and $P^{V\setminus S}_\lambda$ agree \cite[Lemma~3.1]{CVZ-2018}. We write $P^b_\lambda$ for $b=\{S,V\setminus S\}$.

If $b$ and $b'$ do not cross, then $P^b_\lambda$ and $P^{b'}_\mu$ commute \cite[Lemma~3.2]{CVZ-2018}. For crossing cuts they need not commute, and the expression below depends on their order \cite[Rem.~3.4]{CVZ-2018}.

\begin{definition}[Upper quantum functional {\cite[Def.~3.3]{CVZ-2018}}]\label{def:upperQF}
Let $\cB\subseteq\bipart(V)$ be laminar (\cref{def:laminar}) and $\theta\in\Pd(\cB)$. For a complex $V$-tensor $t\ne0$ put
\[E^\theta(t):=\sup\left\{\sum_{b\in\cB}\theta(b)H(\lambda_b/n)\biggm| n\ge1,\ \lambda_b\vdash n,\ \prod_{b\in\cB}P^b_{\lambda_b}t^{\otimes n}\ne0\right\},\qquad\Fth(t):=2^{E^\theta(t)},\]
and $\Fth(0):=0$. Here $H(\lambda/n)$ is the Shannon entropy of $(\lambda_1/n,\lambda_2/n,\dots)$.
\end{definition}

\begin{proposition}[{\cite[Thm.~3.5, Thm.~3.24]{CVZ-2018}}]\label{prop:upperQF}
Let $\cB$ be laminar and $\theta\in\Pd(\cB)$. Then
\[\Fth(\unit r)=r,\qquad\Fth(s\oplus t)\le\Fth(s)+\Fth(t)\qquad\text{and}\qquad\Fth(s\otimes t)\le\Fth(s)\Fth(t),\]
and $\Fth$ is monotone under degeneration \cite[Thm.~3.5]{CVZ-2018}. Moreover $\Flo\le\Fth$ \cite[Thm.~3.24]{CVZ-2018}.
\end{proposition}

\begin{lemma}[The upper functional is bounded by the geometric mean]\label{lem:Fth-le-w}
For laminar $\cB$ and $\theta\in\Pd(\cB)$,
\[\Flo\le\Fth\le\wt.\]
\end{lemma}

\begin{proof}
Let $U_b\subseteq V_{S_b}$ be the column space of the $S_b$-flattening of $t$, so that $\dim U_b=R_b(t)$. The vector $t^{\otimes n}$ lies in $U_b^{\otimes n}\otimes V_{V\setminus S_b}^{\otimes n}$. The projector $P^b_\lambda$ preserves this subspace and vanishes on it when $\lambda$ has more than $R_b(t)$ rows. Hence a nonzero product in \cref{def:upperQF} forces $H(\lambda_b/n)\le\log R_b(t)$ for every $b$. This is \cite[Prop.~3.2]{BCFLN-2604}. The first inequality is \cref{prop:upperQF}.
\end{proof}

\subsection{Which quantum functionals are spectral points}\label{sec:qf-spectral}

A weight $\theta$ is \emph{singleton} if every cut in $\supp\theta$ is a singleton cut. All statements in the next proposition are over $\C$.

\begin{proposition}[Spectral points among the quantum functionals]\label{prop:singletonQF}
Let $k:=|V|$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{qf:singleton} \emph{Singleton weights, every $k$.} If $\theta$ is singleton, then $E^\theta=E_\theta$ (with $E^\theta$ taken over $\supp\theta$) \cite[Thm.~3.30]{CVZ-2018} and $\Fth=\Flo\in\DC V$ \cite[Cor.~3.31]{CVZ-2018}; see also \cite[Cor.~2.20]{BCFLN-2604}. These are the \emph{singleton quantum functionals}. For $k\le3$ every cut is a singleton cut, so every weight is singleton.
\item\label{qf:differ} \emph{Non-singleton weights, $k\ge4$.} If $\cB$ is laminar and $\theta\in\Pd(\cB)$ is not singleton, then $E_\theta(t)<E^\theta(t)$ for some $t$ \cite[Thm.~3.1]{BCFLN-2604}. For every non-singleton $\theta$, laminar or not, $\Flo\notin\DC V$ \cite[Thm.~3.14]{BCFLN-2604}.
\item\label{qf:laminar} \emph{Laminar upper functionals.} For laminar $\cB$ and every $\theta\in\Pd(\cB)$, $\Fth\in\DC V$, and $\Fth$ is the largest element of $\DC V$ dominated by $\wt$ \cite[Thm.~6.8]{VZ-2611} (\cref{thm:VZ68}).
\end{enumerate}
\end{proposition}

\subsection{Flattening ranks and grouping}\label{sec:qf-grouping}

Let $\cB$ be laminar and $\theta\in\Pd(\cB)$, and let $p\in\partn(V)$ be such that both sides of every $b\in\cB$ are unions of parts of $p$. Let $\cB^p:=\{b^p\mid b\in\cB\}$ (\cref{def:merge}) and let $\theta^p(b^p):=\theta(b)$. Then
\begin{equation}\label{eq:Fth-merge}
\Fth=F^{\theta^p}\circ\merge_p.
\end{equation}
Indeed, the operator permuting the $n$ factors of the legs in $S_b$ is, after re-indexing, the operator permuting the $n$ factors of the corresponding legs of $\merge_pt$. So the vectors $\prod_bP^b_{\lambda_b}t^{\otimes n}$ and $\prod_bP^{b^p}_{\lambda_b}(\merge_pt)^{\otimes n}$ coincide, and the two suprema in \cref{def:upperQF} are taken over the same set.

\begin{lemma}[Flattening ranks are quantum functionals]\label{lem:FR-is-QF}
For every cut $b$ and the point mass $\delta_b$, $F^{\delta_b}=R_b$ holds.
\end{lemma}

\begin{proof}
By \eqref{eq:Fth-merge} with $p=b$, $F^{\delta_b}$ is the upper functional of a $2$-tensor with all weight on its only cut. This weight is singleton, so by \cref{prop:singletonQF}\ref{qf:singleton} the functional is a spectral point of $2$-tensors. The only such point is the matrix rank, since every nonzero matrix is equivalent to $\unit r$ with $r$ its rank \cite[Ex.~2.9]{Eto-ITK}. The matrix rank of $\merge_bt$ is $R_b(t)$.
\end{proof}

\begin{lemma}[Grouped singleton quantum functionals]\label{lem:grouped}
Let $\pi\in\partn(V)$ with $|\pi|\ge2$ and let $\theta\in\Pd(\pi)$ be a singleton weight on the $\pi$-tensors. Then $\Fth\circ\merge_\pi\in\DC V$ holds. It equals the laminar upper functional $F^{\tilde\theta}$ of $V$-tensors, where $\tilde\theta$ puts weight $\theta(P)$ on the cut $\{P,V\setminus P\}$ for $P\in\pi$ (for $|\pi|=2$ both weights fall on the same cut).
\end{lemma}

\begin{proof}
Spectrality follows from \cref{prop:singletonQF}\ref{qf:singleton} and \cite[Lemma~6.4]{VZ-2611}. The identity is \eqref{eq:Fth-merge} with $p=\pi$.
\end{proof}

For $|\pi|=2$ the point $\Fth\circ\merge_\pi$ is a flattening rank (\cref{lem:FR-is-QF}). For the partition of $V$ into single legs it is a singleton quantum functional. Grouped singleton quantum functionals of four-leg tensors already appear in \cite[App.~B.3 and Rem.~C.15]{Eto-ITK}, and the construction is mentioned after \cite[Problem~4.4]{BCFLN-2604}.

\subsection{Basic examples}\label{sec:qf-examples}

\begin{example}[Unit and rank-one tensors]\label{ex:unit}
Every marginal of $\unit r$ is $I_r/r$ on its support, so $\Flo(\unit r)=\Fth(\unit r)=\wt(\unit r)=r$ for every laminar $\theta$ \cite[Thm.~3.5(1), Ex.~3.18]{CVZ-2018}. If $t=\bigotimes_vt_v$ with all $t_v\ne0$, then $t\cong\unit1$ and $\Flo(t)=\Fth(t)=\wt(t)=1$.
\end{example}

\begin{example}[Wires]\label{ex:wire}
Let $e=uv$ be a pair of legs and $m\ge1$. The \emph{wire} $\Wire{e}{m}$ is the $V$-tensor with alphabets $[m]$ on $u$ and $v$, alphabets of size $1$ on the other legs, and entries $\delta_{xy}$, where $x,y$ are the indices at $u,v$; it is the graph tensor $\langle H;m\rangle$ of \cite[Def.~4.11]{VZ-2611} for the graph $H$ with the single edge $e$.

Its flattening rank $R_b(\Wire{e}{m})$ is $m$ if the cut $b$ separates $u$ from $v$ and $1$ otherwise, and $\Wire{e}{m}\otimes\Wire{e}{m'}\cong\Wire{e}{mm'}$ (the same array, re-indexed).

With the standard inner products, the marginal of $\Wire{e}{m}$ on a side of $b$ is $I_m/m$ if $b$ separates $u$ from $v$, and a rank-one projector otherwise. Let $\alpha_\theta(e)$ be the sum of $\theta(b)$ over the cuts $b\in\cB$ that separate $u$ from $v$. Then
\[H_\theta(\Wire{e}{m})=\alpha_\theta(e)\log m=\log\wt(\Wire{e}{m}).\]
Together with \cref{lem:Fth-le-w} this gives
\[\Flo(\Wire{e}{m})=\Fth(\Wire{e}{m})=\wt(\Wire{e}{m})=m^{\alpha_\theta(e)}.\]

For $m=2$ this is \cite[Lemma~4.13]{BCFLN-2604}.
\end{example}

\begin{example}[W-tensors]\label{ex:Wtensor}
Write $e_ie_je_l$ for $e_i\otimes e_j\otimes e_l$ and let
\[W:=e_2e_1e_1+e_1e_2e_1+e_1e_1e_2\quad\text{and}\quad W_{(4)}:=e_2e_1e_1e_1+e_1e_2e_1e_1+e_1e_1e_2e_1+e_1e_1e_1e_2.\]
Every flattening rank of $W$ and of $W_{(4)}$ is $2$, so $\wt=2$ on both.

(a) \emph{Three legs.} For $\theta=(\theta_A,\theta_B,\theta_C)$,
\[\log\Fth(W)=\log\Flo(W)=\max_{q\in\Pd(\{A,B,C\})}\big(\theta_Ah(q_A)+\theta_Bh(q_B)+\theta_Ch(q_C)\big)\]
\cite[Ex.~4.8]{CVZ-2018}. For the uniform weight the function maximized is concave and symmetric, so the maximum is attained at $q=(\frac13,\frac13,\frac13)$ and
\[\Fth(W)=2^{h(1/3)}=3\cdot2^{-2/3}\approx1.8899<2=\wt(W).\]
This value is not an integer, so the uniform singleton quantum functional is not a flattening rank.

(b) \emph{Four legs.} Let $\theta$ be a weight on $\Bmax$, with $\theta_{AB}$ on $AB|CD$ and $\theta_i$ on $i|{\rm rest}$. By \cite[Thm.~4.24]{BCFLN-2604} and its proof,
\[\log\Fth(W_{(4)})=\log\Flo(W_{(4)})=\max_{q\in\Pd(\{A,B,C,D\})}\left(\theta_{AB}h(q_A+q_B)+\sum_{i\in\{A,B,C,D\}}\theta_ih(q_i)\right).\]
For the uniform singleton weight and for the uniform weight on $\Bmax$ the function maximized is concave and invariant under a group acting transitively on the legs, so the maximum is attained at the uniform $q$, and the values of $\Fth(W_{(4)})$ are
\[2^{h(1/4)}=4\cdot3^{-3/4}\approx1.7548\quad\text{and}\quad2^{(1+4h(1/4))/5}=2^{9/5}3^{-3/5}\approx1.8013,\]
respectively.
\end{example}

The upper and lower functionals agree on the wires, $W$ and $W_{(4)}$ because these tensors are laminar-quantum-robust \cite[Def.~4.1, Thm.~4.6, Cor.~4.25]{BCFLN-2604}.

%% file: sections/sec5_laminar.tex
\section{Laminar families and laminar quantum functionals}\label{sec:laminar}

\subsection{Crossing cuts, laminar families and their trees}\label{sec:laminar-def}

\begin{definition}[Crossing and laminar]\label{def:laminar}
Two cuts $b=\{X_1,X_2\}$ and $b'=\{Y_1,Y_2\}$ of $V$ \emph{cross} if the four intersections $X_i\cap Y_j$ are all nonempty. A family $\cB\subseteq\bipart(V)$ is \emph{laminar} if no two of its cuts cross. Laminar families are called \emph{non-crossing} in \cite{CVZ-2018,VZ-2611}; the word laminar is from \cite{BCFLN-2604}.
\end{definition}

Since $X_1\cap Y_1=\emptyset$ means $X_1\subseteq Y_2$, two cuts do not cross exactly when a side of one is contained in a side of the other. In terms of the sides $S_b$ not containing the reference leg (\cref{def:cut}) this reads as follows.

\begin{lemma}[Trees of laminar families]\label{lem:tree}
Let $\cB\subseteq\bipart(V)$ and let $S_b$ be the side of $b$ not containing the reference leg.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two cuts $b,b'$ do not cross if and only if $S_b$ and $S_{b'}$ are nested or disjoint. Hence $\cB$ is laminar if and only if the sets $S_b$, $b\in\cB$, are pairwise nested or disjoint.
\item If $\cB$ is laminar, the family $\{S_b\mid b\in\cB\}\cup\{V\}$, ordered by inclusion, is a rooted tree with root $V$: every $S_b\ne V$ has a unique smallest proper superset in the family, its parent. We call it the \emph{tree of $\cB$}. The edge from $S_b$ to its parent is labeled by the cut $b$, and each vertex $X$ carries the set of legs $X\setminus\bigcup\{X'\mid X'\text{ a child of }X\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $r$ be the reference leg, so that $r\notin S_b\cup S_{b'}$. The sides of $b$ are $S_b$ and $V\setminus S_b$, those of $b'$ are $S_{b'}$ and $V\setminus S_{b'}$. Of the four inclusions ``a side of $b$ is contained in a side of $b'$'', $S_b\subseteq S_{b'}$ is nesting, $S_b\subseteq V\setminus S_{b'}$ is disjointness, $V\setminus S_b\subseteq V\setminus S_{b'}$ is the nesting $S_{b'}\subseteq S_b$, and $V\setminus S_b\subseteq S_{b'}$ is impossible because $r$ lies in the left side and not in the right one. The same holds with $b$ and $b'$ exchanged.

(ii) The proper supersets of $S_b$ in the family are pairwise nested, by (i), and $V$ is one of them; so a unique smallest one exists. A finite set with a parent function in which every element other than the root has a parent strictly above it is a rooted tree.
\end{proof}

The tree depends on the choice of the reference leg (\cref{fig:crossing}), whereas the laminarity of $\cB$ does not.

\input{figures/fig2_crossing}

\subsection{The geometric mean of the flattening ranks}\label{sec:weights}

\begin{remark}[The geometric mean is not a spectral point]\label{rem:w-not-spectral}
The weighted geometric mean of nonnegative vectors is concave and homogeneous of degree one, hence superadditive:
\[\wt(s\oplus t)\ge\wt(s)+\wt(t),\]
with equality only when the rank vectors $(R_b(s))_b$ and $(R_b(t))_b$ are proportional on $\supp\theta$.

For instance, for the uniform weight on $\Bmax$ and the wires $\Wire{AB}{m}$, $\Wire{AC}{m}$ of \cref{ex:wire}, the rank vectors on the cuts $A|BCD$, $B|ACD$, $C|ABD$, $D|ABC$, $AB|CD$ are $(m,m,1,1,1)$ and $(m,1,m,1,m)$, which are not proportional, so
\[\wt(\Wire{AB}{m}\oplus\Wire{AC}{m})>\wt(\Wire{AB}{m})+\wt(\Wire{AC}{m})\]
for $m\ge2$.

Thus $\wt$ is in general not a spectral point.
\end{remark}

\subsection{Jointly irreducible tensors and the construction of Vrana and Zuiddam}\label{sec:VZ}

\begin{definition}[Jointly irreducible tensors {\cite[\S3.1]{VZ-2611}}]\label{def:irr}
A complex $V$-tensor $a\in\bigotimes_vV_v$ is \emph{concise} if its support $\supp_{\{v\}}(a)$ is all of $V_v$ for every leg $v$. A nonzero class in $\Sc_{\C,V}$ is \emph{jointly irreducible} if it has a concise representative $a$ together with a finite group $G$ and representations $\rho_v\colon G\to GL(V_v)$ such that $(\bigotimes_v\rho_v(g))a=a$ for all $g\in G$ and every $\rho_v$ is irreducible.

Let $\Irr_V\subseteq\Sc_{\C,V}$ be the set of jointly irreducible classes and let $\IrrQ_V$ be the set of rational $V$-tensors whose complexification lies in $\Irr_V$. For $V=[k]$ we write $\Irr_k$, and for a set partition $p$ we write $\Irr_p$ for the $p$-tensors.
\end{definition}

The unit tensors $\unit r$ are jointly irreducible \cite[\S3.1]{VZ-2611}, as are the graph tensors of \cite[Def.~4.11]{VZ-2611}, in particular the wires \cite[Prop.~6.14]{VZ-2611}; the $W$ tensor of \cref{ex:Wtensor} is not: if it were, \cref{prop:VZ51}, \cref{thm:VZ24}(iii), (v) and \cref{thm:VZ68}(b) below would give $\Fth(W)=\wt(W)=2$ for the uniform singleton weight, whereas $\Fth(W)=3\cdot2^{-2/3}$.

Let $\Sc$ be a Strassen semiring in the sense of \cite[\S2]{VZ-2611}, in our case $\Sc=\Sc_{\C,V}$, and let $A\subseteq\Sc\setminus\{0\}$. The semiring is \emph{$A$-decomposable} \cite[Def.~2.1]{VZ-2611} if $A$ is closed under multiplication and contains the positive integers, every $s\ne0$ dominates some $a\in A$, and every $s\ne0$ has asymptotic $A$-length $1$; we use this notion only through the quoted results below.

A function $w\colon A\to\R_{\ge0}$ is \emph{$A$-good} \cite[Def.~2.2]{VZ-2611} if it is multiplicative, $w(r)=r$ for positive integers $r$, and $a\restr\sum_ja_j$ with $a,a_j\in A$ implies $w(a)\le\sum_jw(a_j)$. Following \cite[Def.~2.3]{VZ-2611}, for such $w$ we define
\[F_w(s):=\sup\left\{w(a)^{1/n}\biggm| n\ge1,\ a\in A,\ a\restr s^{n}\right\}.\]

\begin{theorem}[{\cite[Thm.~2.4]{VZ-2611}}]\label{thm:VZ24}
Let $\Sc$ be $A$-decomposable and $w$ be $A$-good. Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F_w\in\Spec(\Sc)$;
\item for $s\ne0$, $n\ge1$ and every $A$-decomposition $a_1,\dots,a_q$ of $s^n$ one has $\max_jw(a_j)\le F_w(s)^n\le\sum_jw(a_j)$;
\item $F_w=w$ on $A$;
\item every $g\in\Spec(\Sc)$ with $g\le w$ on $A$ satisfies $g\le F_w$;
\item if $v\colon\Sc\to\R_{\ge0}$ is multiplicative and monotone with $w\le v$ on $A$, then $F_w\le v$;
\item $F_w$ is the unique element of $\Spec(\Sc)$ agreeing with $w$ on $A$.
\end{enumerate}
\end{theorem}

\begin{proposition}[{\cite[Prop.~5.1]{VZ-2611}}]\label{prop:VZ51}
Let $f\in\DC{m}$ and $\theta\in\Pd(\{0,1,\dots,m\})$, and put
\[w(s):=f(s)^{\theta_0}\prod_{i=1}^mR_i(s)^{\theta_i}.\]
Then $w$ is $\Irr_m$-good and $F_w$ is the unique element of $\DC{m}$ agreeing with $w$ on $\Irr_m$.
\end{proposition}

\begin{lemma}[{\cite[Lemma~6.4]{VZ-2611}}]\label{lem:VZ64}
Let $p\in\partn([k])$ with $|p|\ge2$ and $g\in\DC{p}$. Then $g\circ\merge_p\in\DC{k}$.
\end{lemma}

\Cref{prop:VZ51} admits one arbitrary spectral point $f$ next to the flattening ranks at single legs; this is the shape of the input that the main theorem uses. Vrana and Zuiddam observe \cite[Prop.~6.1]{VZ-2611} that for $k\le4$ a laminar family contains at most one cut without a singleton side, so that \cref{prop:VZ51} applies with $f=R_b$ for that cut and $\wt$ is $\Irr_4$-good.

For $k\ge5$ this fails: for $\cB=\{AB|CDE,\,CD|ABE\}$ and $\theta=(\frac12,\frac12)$ the weight $\wt$ is not $\Irr_5$-good \cite[Ex.~6.2]{VZ-2611}, and a spectral point agreeing with $\wt$ on $\Irr_5$ does not exist.

\subsection{Repeated interpolation and the theorem of Vrana and Zuiddam}\label{sec:VZ68}

The construction of \cite[\S6]{VZ-2611} for a general laminar $\cB$ proceeds cut by cut. The cuts of $\supp\theta$ are listed in a suitable order; at step $j$ the legs are merged along the coarsest common refinement $p_j$ of the first $j$ cuts, so that the $j$-th cut becomes a cut with a single part on one side, and the spectral point obtained so far is interpolated, by \cite[Thm.~2.10]{VZ-2611}, towards the flattening rank at that cut with the share prescribed by $\theta$.

The result $f_\theta$ is a spectral point with $f_\theta\le\wt$ \cite[Thm.~6.6]{VZ-2611}, and the last partition $p_N$ is the coarsest common refinement $p(\supp\theta)$ of \cref{def:pB}, which is $p(\cB)$ when $\theta(b)>0$ for all $b\in\cB$. The main theorem of \cite{VZ-2611} on laminar families identifies $f_\theta$ with the upper quantum functional.

\Needspace{9\baselineskip}
\begin{theorem}[{\cite[Thm.~6.8]{VZ-2611}}]\label{thm:VZ68}
Let $\cB\subseteq\bipart([k])$ be laminar and $\theta\in\Pd(\cB)$. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Fth\in\DC{k}$;
\item $\Fth$ is the largest element of $\DC{k}$ that is bounded above by $\wt$;
\item $\Fth=f_\theta$ for every admissible order of the cuts.
\end{enumerate}
\end{theorem}

For $k\ge5$ the equality $\Fth=\wt$ on $\Irr_k$ can fail \cite[Ex.~6.2]{VZ-2611}; in \cref{sec:main} the corresponding equality is used after merging along $p(\cB)$.

%% file: figures/fig2_crossing.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fg]
  \newcommand\lmTab[8]{\begin{scope}[shift={(2.3,0.98)}]
    \node[text=fgB] at (0.75,0.42) {$#3$}; \node[text=fgB] at (1.6,0.42) {$#4$};
    \node[text=fgA] at (0,0) {$#1$};  \node[text=fgA] at (0,-0.5) {$#2$};
    \node at (0.75,0) {$#5$}; \node at (1.6,0) {$#6$}; \node at (0.75,-0.5) {$#7$}; \node at (1.6,-0.5) {$#8$};
    \draw[fg ghost] (0.35,0.62) -- (0.35,-0.72) (-0.35,0.22) -- (2.05,0.22);\end{scope}}
  \newcommand\lmTtl[3]{\node[fg panel] at (-0.5,2.15) {(#1)}; \node[anchor=north west,inner sep=0pt] at (0.12,2.13) {#2};
    \node[anchor=west,inner sep=0pt] at (-0.45,-0.85) {#3};}
  \begin{scope}
    \lmcoords \lmTtl{a}{crossing}{$AB|CD$ and $AC|BD$}
    \lmbox{lm cut}{A}{B}{0.29}\lmbox{lm second}{A}{C}{0.37}\lmlegs{A,B,C,D}{lm leg}
    \lmTab{AB}{CD}{AC}{BD}{A}{B}{C}{D}
  \end{scope}
  \begin{scope}[xshift=5.25cm]
    \lmcoords \lmTtl{b}{non-crossing, nested}{$AB|CD$ and $A|BCD$}
    \lmbox{lm cut}{A}{B}{0.38}\lmbox{lm second}{A}{A}{0.27}\lmlegs{A,B,C,D}{lm leg}
    \lmTab{AB}{CD}{A}{BCD}{A}{B}{\varnothing}{CD}
  \end{scope}
  \begin{scope}[xshift=10.5cm]
    \lmcoords \lmTtl{c}{non-crossing, disjoint}{$AB|CD$ and $C|ABD$}
    \lmbox{lm cut}{A}{B}{0.31}\lmbox{lm second}{C}{C}{0.29}\lmlegs{A,B,C,D}{lm leg}
    \lmTab{AB}{CD}{C}{ABD}{\varnothing}{AB}{C}{D}
  \end{scope}
\end{tikzpicture}%
\caption{Pairs of cuts of $\{A,B,C,D\}$, with the four intersections of their sides. (a) All four intersections are nonempty and the cuts cross. (b), (c) One intersection is empty and the cuts do not cross; the sides not containing $D$ are nested in (b) and disjoint in (c). Which of the two occurs depends on the choice of the reference leg $D$; whether the cuts cross does not.}
\label{fig:crossing}
\end{figure}

%% file: sections/sec6_internal_cuts.tex
\section{Common refinements and internal cuts}\label{sec:internal}

Throughout this section $\cB\subseteq\bipart(V)$ is a nonempty laminar family, $k=|V|$, and $S_b$ is the side of $b$ not containing the reference leg (\cref{sec:laminar}).

\begin{definition}[Coarsest common refinement]\label{def:pB}
The \emph{coarsest common refinement} of $\cB$ is the partition $p(\cB)\in\partn(V)$ in which two legs lie in the same part if and only if no cut of $\cB$ separates them. It is the partition $p_N$ reached at the end of the repeated interpolation of Vrana and Zuiddam \cite[\S6.5]{VZ-2611}. A cut $b\in\cB$ is \emph{$p(\cB)$-singleton} if one of its two sides is a single part of $p(\cB)$.
\end{definition}

Legs in the same part of $p(\cB)$ lie on the same side of every cut of $\cB$. Hence every side of every $b\in\cB$ is a union of parts, $b$ is also a bipartition $b^p$ of the set of parts, and
\[R_b(t)=R^p_{b^p}(\merge_pt)\]
for $p=p(\cB)$. A $p(\cB)$-singleton cut becomes, after merging, a singleton cut $P|\text{rest}$ of the $|p|$-leg tensor.

\input{sections/sec6_w1_psingleton}

\begin{definition}[Internal cuts]\label{def:internal}
A cut $b\in\cB$ is an \emph{internal cut of $\cB$} if it is not $p(\cB)$-singleton.
\end{definition}

The notion is relative to the family $\cB$. An internal cut has at least two legs on each side, but the converse fails.

\begin{example}[Three families on four legs]\label{ex:threefamilies}
Let $V=\{A,B,C,D\}$ and consider the three families of \cref{fig:refinement}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\cB=\{AB|CD\}$: $p(\cB)=\{AB,CD\}$; both sides of $AB|CD$ are parts, and there is no internal cut.
\item $\cB=\{AB|CD,\,A|BCD\}$: $p(\cB)=\{A,B,CD\}$; the side $CD$ is a part, so $AB|CD$ is $p(\cB)$-singleton, and there is no internal cut.
\item $\cB=\{AB|CD,\,A|BCD,\,C|ABD\}$: $p(\cB)=\{A,B,C,D\}$; neither $AB$ nor $CD$ is a part, and $AB|CD$ is the unique internal cut.
\end{enumerate}
The cut $AB|CD$ has two legs on each side in all three families and is internal only in (3). In (1) and (2), after merging along $p(\cB)$ it becomes a singleton cut ($CD|\text{rest}$) of a tensor with two or three legs; in (3) merging changes nothing and $AB|CD$ remains a $2|2$ cut.
\end{example}

\input{figures/fig3_refinement}

\begin{lemma}[Heredity to subfamilies]\label{lem:heredity}
If $\cB'\subseteq\cB$ and $b\in\cB'$ is $p(\cB)$-singleton, then $b$ is $p(\cB')$-singleton. Hence every internal cut of $\cB'$ is an internal cut of $\cB$.
\end{lemma}

\begin{proof}
Both conditions of \cref{lem:psingleton} are universal statements over $\cB$, which remain true over $\cB'\subseteq\cB$.
\end{proof}

The \emph{tree} of $\cB$ (\cref{lem:tree}) has the vertices $V$ and $S_b$ for $b\in\cB$; the parent of $S_b$ is the smallest member of $\{S_{b'}\mid b'\in\cB\}\cup\{V\}$ strictly containing $S_b$, and the edge from $S_b$ to its parent is identified with $b$. The \emph{label} of a vertex $X$ is the set of legs of $X$ that lie in no child of $X$. A \emph{leaf} is a vertex of degree one.

\Needspace*{10\baselineskip}
\begin{lemma}[Internal cuts in the tree]\label{lem:tree-internal}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item The nonempty labels are exactly the parts of $p(\cB)$, and every vertex of degree at most two has a nonempty label.
\item A cut $b\in\cB$ is internal if and only if neither end of the edge $b$ is a leaf.
\item If $k\ge3$, then $\cB$ has at most $k-3$ internal cuts.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By laminarity the members of $\{S_b\}\cup\{V\}$ containing a leg $v$ form a chain; its smallest element $X_v$ is the unique vertex whose label contains $v$.

If $X_i=X_j$, every $S_b$ containing $i$ contains $X_i\ni j$, and conversely, so no cut separates $i$ and $j$. If $j\in X_i$ and $i\in X_j$, then $X_j\subseteq X_i$ and $X_i\subseteq X_j$ by minimality. Hence if $X_i\ne X_j$, after exchanging $i$ and $j$ if necessary, $j\notin X_i$; then $X_i\ne V$, so $X_i=S_b$ for some $b\in\cB$, and $b$ separates $i$ and $j$.

A non-root vertex without children has label $S_b\neq\emptyset$; a non-root vertex with exactly one child $S'$ has label $\supseteq S_b\setminus S'\ne\emptyset$; the root contains the reference leg in its label. These are all vertices of degree at most two.

(ii) The lower end $S_b$ is a leaf exactly when it has no children, that is, when $S_b$ is minimal. A non-root vertex with a child has degree at least two, so the upper end is a leaf exactly when it is the root $V$ with $S_b$ as its only child, that is, when $S_b$ contains every $S_{b'}$. Now apply \cref{lem:psingleton}.

(iii) Let the tree have $n=|\cB|+1$ vertices, of which $n_1$ are leaves, $n_2$ have degree two and $n_3$ have degree at least three. If $n=2$ the single cut is not internal by (ii). Let $n\ge3$. Then no edge joins two leaves, so by (ii) the number of internal cuts is $(n-1)-n_1=n_2+n_3-1$. The degree sum $2(n-1)\ge n_1+2n_2+3n_3$ gives $n_3\le n_1-2$, hence $n_2+n_3-1\le n_1+n_2-3$.

By (i) the $n_1+n_2$ vertices of degree at most two have pairwise disjoint nonempty labels, so $n_1+n_2\le k$.
\end{proof}

\begin{definition}[The class $\cC$]\label{def:classC}
Let $\cC$ be the class of nonempty laminar families of bipartitions with at most one internal cut.
\end{definition}

By \cref{lem:heredity}, $\cC$ is closed under passing to nonempty subfamilies. \Cref{thm:M} concerns the weights $\theta\in\Pd(\cB)$ with $\supp\theta\in\cC$.

\begin{lemma}[Four legs]\label{lem:fourlegs}
Every nonempty laminar $\cB\subseteq\bipart(\{A,B,C,D\})$ lies in $\cC$. The families with exactly one internal cut are those containing a $2|2$ cut $P|Q$, a singleton cut separating the two legs of $P$ and a singleton cut separating the two legs of $Q$; up to relabeling of the legs, the maximal family of this kind is
\[\Bmax=\{A|BCD,B|ACD,C|ABD,D|ABC,AB|CD\},\]
with $p(\Bmax)=\{A,B,C,D\}$ and the internal cut $AB|CD$. Up to relabeling of the legs there are three types of families with an internal cut (\cref{prop:count4}).
\end{lemma}

\begin{proof}
A singleton cut $\{i\}|\text{rest}$ is never internal, since $\{i\}$ is a part of $p(\cB)$. The remaining candidates are the three $2|2$ cuts $AB|CD$, $AC|BD$, $AD|BC$, any two of which cross, so a laminar family contains at most one of them. A $2|2$ cut $P|Q$ is internal exactly when neither $P$ nor $Q$ is a part, that is, when $\cB$ contains a singleton cut separating the two legs of $P$ and one separating the two legs of $Q$.
\end{proof}

\begin{proposition}[Laminar families on four legs]\label{prop:count4}
There are $63$ nonempty laminar families on four legs. Of these, $36$ have no internal cut and $27$ have exactly one, nine for each $2|2$ cut. Up to relabeling of the legs the $27$ families form three types: $P|Q$ with one singleton cut on each side ($12$ families, $3$ cuts), with two singleton cuts on one side and one on the other ($12$ families, $4$ cuts), and with all four singleton cuts ($3$ families, the relabellings of $\Bmax$).
\end{proposition}

\begin{proof}
Two singleton cuts never cross, and a $2|2$ cut crosses no singleton cut, while any two $2|2$ cuts cross. A laminar family is therefore a set of singleton cuts together with at most one $2|2$ cut, giving $2^4\cdot4-1=63$ nonempty families.

By \cref{lem:fourlegs} a family with an internal cut $P|Q$ consists of $P|Q$, a nonempty set of singleton cuts inside $P$ ($3$ choices) and one inside $Q$ ($3$ choices), and nothing else; this gives $9$ families for each of the three $2|2$ cuts. Sorting the $3\cdot3$ choices by the number of singleton cuts gives $4+4+1$ families per $2|2$ cut, and the symmetric group of the legs acts transitively on each type.
\end{proof}

For five or more legs the hypothesis $\cB\in\cC$ is a restriction.

\begin{example}[Five legs]\label{ex:fivelegs}
Let $V=\{A,B,C,D,E\}$ and
\[\Bmin=\{A|BCDE,\ C|ABDE,\ AB|CDE,\ CD|ABE\}.\]
Here $p(\Bmin)$ consists of the five singletons, and neither $AB|CDE$ nor $CD|ABE$ has a single part as a side, so $\Bmin$ has two internal cuts and $\Bmin\notin\cC$. Its tree is a path (\cref{fig:trees}(c)), and $\Bmin$ is the family of prefix cuts of the linear order $A<B<E<D<C$.

No laminar family outside $\cC$ has fewer than four cuts: with $n_1\ge2$ leaves the number of internal cuts in the proof of \cref{lem:tree-internal} is $|\cB|-n_1\le|\cB|-2$. With exactly four cuts the tree is a path with two leaves; for $k=5$ its five vertices carry one leg each by \cref{lem:tree-internal}(i), so these families are the prefix families of the $5!/2=60$ linear orders up to reversal.

By contrast, the subfamily $\{AB|CDE,\,CD|ABE\}$ of $\Bmin$, which is the family of \cite[Ex.~6.2]{VZ-2611}, has $p=\{AB,CD,E\}$ and no internal cut, so it lies in $\cC$ (\cref{fig:trees}(b)).

Finally, $\Bbr=\Bmin\cup\{E|ABCD\}$ also has $p(\Bbr)$ discrete and the two internal cuts $AB|CDE$ and $CD|ABE$; it is not a chain, and it is not minimal outside $\cC$, since it contains $\Bmin$.
\end{example}

\input{figures/fig4_trees}

\input{sections/sec6_w1_merge}

%% file: sections/sec6_w1_psingleton.tex
\begin{lemma}\label{lem:psingleton}
Let $\cB$ be laminar and $b\in\cB$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $S_b$ is a part of $p(\cB)$ if and only if there is no $b'\in\cB$ with $S_{b'}\subsetneq S_b$.
\item $V\setminus S_b$ is a part of $p(\cB)$ if and only if $S_{b'}\subseteq S_b$ for every $b'\in\cB$.
\end{enumerate}
Thus $b$ is $p$-singleton if and only if $S_b$ is minimal in $\{S_{b'}\mid b'\in\cB\}$ or contains every $S_{b'}$.
\end{lemma}

\begin{proof}
(i) The cut $b$ separates $S_b$ from its complement, so $S_b$ fails to be a part exactly when some $b'$ separates two elements of $S_b$, that is, $S_{b'}\cap S_b\ne\emptyset$ and $S_b\not\subseteq S_{b'}$; by laminarity this means $S_{b'}\subsetneq S_b$.

(ii) Since the reference leg lies in $V\setminus S_b$ and not in $S_{b'}$, the inclusion $V\setminus S_b\subseteq S_{b'}$ never holds, so $b'$ separates two elements of $V\setminus S_b$ exactly when $S_{b'}\cap(V\setminus S_b)\neq\emptyset$, that is, $S_{b'}\not\subseteq S_b$.
\end{proof}

%% file: figures/fig3_refinement.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fg]
  \node[anchor=west,align=left] at (0,0.55) {cuts of $\cB$};
  \node[anchor=west,align=left] at (0,-1.75) {parts of $p(\cB)$};
  \node[anchor=west,align=left] at (0,-3.65) {tree of $\cB$};
  \node[anchor=west,align=left] at (0,-4.75) {internal cuts};
  \newcommand\lmTtl[2]{\node[fg panel] at (-0.75,2.15) {(#1)}; \node[anchor=north west,inner sep=0pt] at (-0.12,2.13) {#2};}
  \begin{scope}[xshift=3.15cm]
    \lmcoords \lmTtl{a}{$\{AB|CD\}$}
    \lmbox{lm cut}{A}{B}{0.38}\lmlegs{A,B,C,D}{lm leg}
    \begin{scope}[yshift=-2.3cm]\lmcoords\lmbox{lm part}{A}{B}{0.29}\lmbox{lm part}{C}{D}{0.29}\lmlegs{A,B,C,D}{lm leg}\end{scope}
    \begin{scope}[yshift=-3.65cm]
      \node[lm vert] (x) at (-0.35,0) {$A\,B$}; \node[lm vert] (y) at (1.45,0) {$C\,D$};
      \draw[lm edge] (x) -- node[above=1pt] {$AB|CD$} (y);\end{scope}
    \node at (0.55,-4.75) {$0$};
  \end{scope}
  \begin{scope}[xshift=6.65cm]
    \lmcoords \lmTtl{b}{$\{AB|CD,\ A|BCD\}$}
    \lmbox{lm cut}{A}{B}{0.38}\lmbox{lm cut}{A}{A}{0.27}\lmlegs{A,B,C,D}{lm leg}
    \begin{scope}[yshift=-2.3cm]\lmcoords\lmbox{lm part}{A}{A}{0.29}\lmbox{lm part}{B}{B}{0.29}\lmbox{lm part}{C}{D}{0.29}\lmlegs{A,B,C,D}{lm leg}\end{scope}
    \begin{scope}[yshift=-3.65cm]
      \node[lm vert] (x) at (-1.1,0) {$A$}; \node[lm vert] (y) at (0.5,0) {$B$}; \node[lm vert] (z) at (2.25,0) {$C\,D$};
      \draw[lm edge] (x) -- node[above=1pt] {$A|BCD$} (y); \draw[lm edge] (y) -- node[above=1pt] {$AB|CD$} (z);\end{scope}
    \node at (0.55,-4.75) {$0$};
  \end{scope}
  \begin{scope}[xshift=12.05cm]
    \lmcoords \begin{scope}[xshift=-1.3cm]\lmTtl{c}{$\{AB|CD,\ A|BCD,\ C|ABD\}$}\end{scope}
    \lmbox{lm intcut}{A}{B}{0.38}\lmbox{lm cut}{A}{A}{0.27}\lmbox{lm cut}{C}{C}{0.29}\lmlegs{A,B,C,D}{lm leg}
    \begin{scope}[yshift=-2.3cm]\lmcoords\foreach\v in {A,B,C,D} {\lmbox{lm part}{\v}{\v}{0.29}}\lmlegs{A,B,C,D}{lm leg}\end{scope}
    \begin{scope}[yshift=-3.65cm]
      \node[lm vert] (x) at (-1.85,0) {$A$}; \node[lm vert] (y) at (-0.25,0) {$B$};
      \node[lm vert] (z) at (1.35,0) {$D$}; \node[lm vert] (w) at (2.95,0) {$C$};
      \draw[lm edge] (x) -- node[above=1pt] {$A|BCD$} (y); \draw[lm intedge] (y) -- node[above=1pt] {$AB|CD$} (z);
      \draw[lm edge] (z) -- node[above=1pt] {$C|ABD$} (w);\end{scope}
    \node at (0.55,-4.75) {$1$};
  \end{scope}
\end{tikzpicture}%
\caption{The coarsest common refinement and the internal cuts of three laminar families. The cut $AB|CD$ belongs to all three. In (a) and (b) at least one of its sides is a single part of $p(\cB)$. In (c) neither side is, and $AB|CD$ is an internal cut (thick). In the tree of $\cB$ the edges are the cuts, the vertices carry the parts of $p(\cB)$, and the internal cuts are the edges that meet no leaf (\cref{lem:tree-internal}).}
\label{fig:refinement}
\end{figure}

%% file: figures/fig4_trees.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fg]
  \newcommand\lmTtl[2]{\node[fg panel] at (-0.6,2.75) {(#1)}; \node[anchor=north west,inner sep=0pt,align=left] at (0.03,2.73) {#2};}
  \begin{scope}
    \lmcoords \lmTtl{a}{four legs: $A|BCD$, $B|ACD$,\\ $C|ABD$, $D|ABC$, $AB|CD$}
    \lmtri{lm cut}{0.47}\lmbox{lm intcut}{A}{B}{0.36}\lmbox{lm cut}{A}{A}{0.26}\lmbox{lm cut}{B}{B}{0.26}\lmbox{lm cut}{C}{C}{0.26}
    \lmlegs{A,B,C,D}{lm leg}
    \begin{scope}[shift={(3.75,0.55)}]
      \node[lm void] (u) at (-0.8,0) {}; \node[lm void] (v) at (0.8,0) {};
      \node[lm vert] (a) at (-1.6,0.65) {$A$}; \node[lm vert] (b) at (-1.6,-0.65) {$B$};
      \node[lm vert] (c) at (1.6,0.65) {$C$}; \node[lm vert] (d) at (1.6,-0.65) {$D$};
      \draw[lm edge] (a)--(u)--(b) (c)--(v)--(d); \draw[lm intedge] (u) -- node[above=2pt] {$AB|CD$} (v);
    \end{scope}
    \node[fg note] at (3.75,-0.8) {one internal cut};
  \end{scope}
  \begin{scope}[xshift=7.1cm]
    \lmcoords \lmTtl{b}{five legs:\\ $AB|CDE$, $CD|ABE$}
    \lmbox{lm cut}{A}{B}{0.34}\lmbox{lm cut}{C}{D}{0.34}\lmlegs{A,B,C,D,E}{lm leg}
    \begin{scope}[shift={(5.2,0.55)}]
      \node[lm vert] (x) at (-2.1,0) {$A\,B$}; \node[lm vert] (e) at (0,0) {$E$}; \node[lm vert] (y) at (2.1,0) {$C\,D$};
      \draw[lm edge] (x) -- node[above=2pt] {$AB|CDE$} (e) -- node[above=2pt] {$CD|ABE$} (y);
    \end{scope}
    \node[fg note] at (5.2,-0.8) {no internal cut};
  \end{scope}
  \begin{scope}[yshift=-4.5cm]
    \lmcoords \lmTtl{c}{five legs: $A|BCDE$, $C|ABDE$, $AB|CDE$, $CD|ABE$}
    \lmbox{lm intcut}{A}{B}{0.36}\lmbox{lm intcut}{C}{D}{0.36}\lmbox{lm cut}{A}{A}{0.26}\lmbox{lm cut}{C}{C}{0.26}
    \lmlegs{A,B,C,D,E}{lm leg}
    \begin{scope}[shift={(8.6,0.55)}]
      \node[lm vert] (a) at (-4.8,0) {$A$}; \node[lm vert] (b) at (-2.4,0) {$B$}; \node[lm vert] (e) at (0,0) {$E$};
      \node[lm vert] (d) at (2.4,0) {$D$}; \node[lm vert] (c) at (4.8,0) {$C$};
      \draw[lm edge] (a) -- node[above=2pt] {$A|BCDE$} (b); \draw[lm edge] (d) -- node[above=2pt] {$C|ABDE$} (c);
      \draw[lm intedge] (b) -- node[above=2pt] {$AB|CDE$} (e); \draw[lm intedge] (e) -- node[above=2pt] {$CD|ABE$} (d);
    \end{scope}
    \node[fg note] at (8.6,-0.8) {two internal cuts};
  \end{scope}
\end{tikzpicture}%
\caption{Laminar families and their trees; internal cuts are thick, and a dot is a vertex carrying no leg. (a) The family $\Bmax$; on four legs a laminar family has at most one internal cut. (b) A family on five legs without internal cuts. (c) The family $\Bmin$, which contains the two cuts of (b) and has two internal cuts; its tree is a path, and it is one of the smallest laminar families outside the class $\cC$ (\cref{ex:fivelegs}).}
\label{fig:trees}
\end{figure}

%% file: sections/sec6_w1_merge.tex
\subsection{Merging and the weight \texorpdfstring{$\wP$}{w\textasciicircum p}}\label{sec:merge}

Fix $\cB\in\cC$ and $\theta\in\Pd(\cB)$ with $\theta(b)>0$ for all $b\in\cB$; put $p:=p(\cB)$ and $m:=|p|$. Since $\cB\ne\emptyset$ we have $m\ge2$, and $\merge_p$ (\cref{def:merge}) maps $k$-tensors to $p$-tensors, with
\[R_b(t)=R^p_{b^p}(\merge_pt)\]
for every $b\in\cB$.

For a $p$-singleton $b\in\cB$ choose a side $P_b$ that is a single part of $p$. If $b\ne b'$ then $P_b\ne P_{b'}$, since $P_b=P_{b'}$ would give $b=\{P_b,V\setminus P_b\}=b'$; and $R_b(t)=R^p_{P_b}(\merge_pt)$.

If $\cB$ has a non-$p$-singleton cut $b_0$, let $S_0:=\{P\in p\mid P\subseteq S_{b_0}\}$, a set of parts with $|S_0|\ge2$ and $|p\setminus S_0|\ge2$, and let $\theta_0:=\theta(b_0)$; otherwise $\theta_0:=0$, there is no $S_0$, and the factor $(R^p_{S_0})^{\theta_0}$ below is omitted.

Define the function on $p$-tensors
\begin{equation}\label{eq:wp}
\wP:=\big(R^p_{S_0}\big)^{\theta_0}\prod_{b\ \text{$p$-singleton}}\big(R^p_{P_b}\big)^{\theta(b)},\qquad\text{so that}\qquad \wt=\wP\circ\merge_p.
\end{equation}
The function $\wP$ is multiplicative and $\restr_\C$-monotone on all of $\Sc_{\C,p}$, with $\wP(\unit r)=r$ and $\wP(0)=0$.

Let $I:=\{P_b\mid b\text{ $p$-singleton}\}\subseteq p$, $\theta_{P_b}:=\theta(b)$, and let the set of \emph{nodes} be
\[\Xn:=\left\{\{P\}\biggm| P\in I\right\}\cup(\{S_0\}\text{ if }\theta_0>0);\]
every node $X\in\Xn$ has $\theta_X>0$ and $\sum_X\theta_X=1$.

%% file: sections/sec7_main.tex
\section{The modularity theorem}\label{sec:main}

\subsection{Statement and logical skeleton}\label{sec:skeleton}

We are in the setting of \cref{sec:merge}: $\cB\in\cC$, $\theta\in\Pd(\cB)$ with $\theta(b)>0$ for all $b\in\cB$, $p=p(\cB)$, $m=|p|\ge2$, nodes $\Xn$ and weight $\wP$ on $p$-tensors, so that $\wt=\wP\circ\merge_p$. The spectral point $\Fw$ of the theorem is defined in \cref{def:Fw} below as $F_{\wP}\circ\merge_p$, where $F_{\wP}$ is the point of \cref{thm:VZ24} for the weight $\wP$ on the merged legs.

\begin{theorem}[Modularity]\label{thm:M}
Let $\cB\in\cC$, $\theta\in\Pd(\cB)$ with $\theta(b)>0$ for all $b\in\cB$, and $\Fw$ as in \cref{def:Fw}. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Fw\in\DC{k}$, $\Fw\le\wt$ on all complex $k$-tensors, $\Fw=\wt$ on $\merge_p^{-1}(\Irr_p)$, and $\Fw$ is the unique element of $\DC{k}$ of the form $g'\circ\merge_p$ with $g'\in\DC{p}$ equal to $\wP$ on $\Irr_p$;
\item for all rational $k$-tensors $S,T$: $S\pM T$ implies $\Fw(S)\le\Fw(T)$.
\end{enumerate}
If $\theta(b)=0$ for some $b$, the statement applies to $\cB':=\supp\theta$, which lies in $\cC$ by \cref{lem:heredity}.
\end{theorem}

Part (a) is quoted from \cite{VZ-2611} (\cref{prop:construction}); part (b) is proved in \cref{sec:proofM}. By the identification $\Fw=\Fth$ of \cite[Thm.~6.8]{VZ-2611} it gives \cref{thmA} (\cref{cor:identification}) and the four-leg corollary.

\begin{corollary}[Four legs]\label{cor:fourlegs}
For $k=4$, every laminar $\cB\subseteq\bipart([4])$ and every $\theta\in\Pd(\cB)$, the functional $\Fth$ is monotone for $\pM$ on rational $4$-tensors.
\end{corollary}

The proof of (b) has five steps; the words \emph{demand} and \emph{supply} refer to the two sides of a relation $a\pM a_1\oplus\dots\oplus a_q$ (\cref{sec:covering}).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{Merging.} Since $S\pM T$ implies $\merge_pS\pM\merge_pT$, it suffices to prove the monotonicity of $g:=F_{\wP}$ on rational $p$-tensors. After merging, every $p$-singleton cut of $\cB$ is a singleton cut, and at most one other cut $S_0$ remains.
\item \emph{The input.} \Cref{prop:VZ51}, with $f=R^p_{S_0}$ if there is an internal cut, provides the properties (V1) $g\in\DC{p}$, (V2) $g\le\wP$ everywhere and (V3) $g=\wP$ on $\Irr_p$.
\item \emph{Decomposition over $\Q$.} The powers $S^{\otimes n}$ and $T^{\otimes n}$ decompose, by projectors onto irreducible $\Q S_n$-summands on each leg, into polynomially many jointly irreducible rational pieces (\cref{lem:Qdecomp}).
\item \emph{The covering lemma.} If an integral demand $a\neq0$ with $g(a)=\wP(a)$ satisfies $a\pM a_1\oplus\dots\oplus a_q$, then $\wP(a)\le\sum_j\wP(a_j)$ (\cref{thm:K}).
\item \emph{Transfer.} The covering lemma, applied to each piece of $S^{\otimes n}$ as demand and the pieces of $T^{\otimes n}$ as supplies, gives $g(S)^n\le\mathrm{poly}(n)\,g(T)^n$, and $n$-th roots give $g(S)\le g(T)$ (\cref{thm:transfer}).
\end{enumerate}

\subsection{The spectral point \texorpdfstring{$\Fw$}{F\_w}}\label{sec:construction}

\begin{proposition}[Construction]\label{prop:construction}
The function $\wP$ is $\Irr_p$-good, and $g:=F_{\wP}$ \textup{(}\cref{sec:VZ} with $A=\Irr_p$ and $\Sc=\Sc_{\C,p}$\textup{)} satisfies
\begin{enumerate}[label=\textup{(V\arabic*)}]
\item $g\in\DC{p}$;
\item $g(s)\le\wP(s)$ for every complex $p$-tensor $s$;
\item $g=\wP$ on $\Irr_p$;
\item[\textup{(V4)}] $g$ is the unique element of $\DC{p}$ agreeing with $\wP$ on $\Irr_p$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply \cref{prop:VZ51} in the semiring $\Sc_{\C,p}$ with $f:=R^p_{S_0}\in\DC{p}$ and $\theta_0:=\theta(b_0)$ (any $f$ and $\theta_0:=0$ if there is no $b_0$), $\theta_{P_b}:=\theta(b)$ and weight $0$ on the remaining legs; the $P_b$ are distinct, so this is a distribution on $\{0\}\cup p$, and the resulting $w$ is $\wP$. Hence $\wP$ is $\Irr_p$-good; (V1), (V3), (V4) are \cref{thm:VZ24}(i), (iii), (vi), the $\Irr_p$-decomposability of $\Sc_{\C,p}$ being part of the proof of \cref{prop:VZ51} (\cite[Lemma~3.5]{VZ-2611}).

For (V2) apply \cref{thm:VZ24}(v) with $v:=\wP$, which is multiplicative and monotone on $\Sc_{\C,p}$ and satisfies $\wP\le\wP$ on $\Irr_p$.
\end{proof}

\begin{definition}[The spectral point $\Fw$]\label{def:Fw}
Put
\[\Fw:=F_{\wP}\circ\merge_p.\]
\end{definition}

Since $\wt=\wP\circ\merge_p$, \cref{lem:VZ64,prop:construction} give the properties of $\Fw$ listed in \cref{thm:M}(a). When $p$ is the partition into singletons, as for $\Bmax$, the map $\merge_p$ is the identity and $\Fw$ is the point described after \cite[Prop.~6.1]{VZ-2611}.

\subsection{Decomposition of powers over \texorpdfstring{$\Q$}{Q}}\label{sec:Qdecomp}

\begin{lemma}[Rational form of {\cite[Lemmas~3.3, 3.4]{VZ-2611}}]\label{lem:Qdecomp}
Let $t\in\bigotimes_{v\in V}\Q^{d_v}$, $|V|=m$, and $n\ge1$. For each $v$ let $(\Q^{d_v})^{\otimes n}=\bigoplus_{j=1}^{q_v}U^{(v)}_j$ be a decomposition into irreducible $\Q S_n$-submodules, $S_n$ permuting the factors, and let $p^{(v)}_j$ be the projector onto $U^{(v)}_j$ along the other summands. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $q_v\le(n+1)^{d_v^2}$;
\item for $J=(j_v)_v$ the tensor $a_J:=(\bigotimes_vp^{(v)}_{j_v})t^{\otimes n}$ is rational, $t^{\otimes n}=\sum_Ja_J$ and $a_J\restr_\Q t^{\otimes n}$;
\item every nonzero $a_J$ lies in $\IrrQ_V$;
\item if $t$ is integral and $D\ge1$ is a common denominator of the entries of all $p^{(v)}_j$, then $D^ma_J$ is integral and $D^ma_J\cong a_J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The projectors $p^{(v)}_j$ are linearly independent elements of $\operatorname{End}_{\Q S_n}((\Q^{d_v})^{\otimes n})$. Under $\operatorname{End}(U^{\otimes n})\cong\operatorname{End}(U)^{\otimes n}$ the $S_n$-equivariant maps correspond to tensors fixed by permuting the factors, and the orbit sums of a product basis form a basis of these, over any field; the orbits correspond to multisets of size $n$ in a set of $d_v^2$ elements, whose number is
\[\binom{n+d_v^2-1}{d_v^2-1}\le(n+1)^{d_v^2-1}.\]

(b) The projectors are rational and $\sum_jp^{(v)}_j=\mathrm{Id}$.

(c) The projectors are $S_n$-equivariant, so $a_J$ is fixed by the diagonal action of $S_n$, and its $v$-support is a nonzero invariant subspace of $U^{(v)}_{j_v}$, hence equal to it. The field $\Q$ is a splitting field of $S_n$: the Specht modules over $\Q$ are absolutely irreducible and give all irreducible $\Q S_n$-modules \cite[Thm.~4.12]{James-1978}. So $U^{(v)}_{j_v}\otimes\C$ is an irreducible $\C S_n$-module, and the complexification of $a_J$ is concise in $\bigotimes_v(U^{(v)}_{j_v}\otimes\C)$ and fixed by the finite group $S_n$ acting irreducibly on each leg: it is jointly irreducible.

(d) A scalar is absorbed into one leg.
\end{proof}

\subsection{The arithmetic covering lemma}\label{sec:covering}

Throughout this subsection $V$ is a set of $m\ge2$ legs, $I\subseteq V$, $\theta_i>0$ for $i\in I$, $\theta_0\ge0$ and $\theta_0+\sum_{i\in I}\theta_i=1$. If $\theta_0>0$, a set $S_0\subseteq V$ with $|S_0|\ge2$ and $|V\setminus S_0|\ge2$ is given, and the set of nodes is $\Xn:=\{\{i\}\mid i\in I\}\cup\{S_0\}$ with $\theta_{\{i\}}:=\theta_i$, $\theta_{S_0}:=\theta_0$; if $\theta_0=0$, there is no $S_0$ and $\Xn:=\{\{i\}\mid i\in I\}$. Thus $\theta_X>0$ for every $X\in\Xn$ and $\sum_X\theta_X=1$. Put
\[w(t):=\prod_{X\in\Xn}R_X(t)^{\theta_X}\quad(t\ne0),\qquad w(0):=0 .\]

The nodes $\{i\}$ are called \emph{leaves} and $S_0$ the \emph{internal node}. In a relation $a\pM a_1\oplus\dots\oplus a_q$ we call $a$ the \emph{demand} and the $a_j$ the \emph{supplies}; for $q=0$ the direct sum is $0$.

\begin{theorem}[Arithmetic covering lemma]\label{thm:K}
Let $g$ be a function on complex $V$-tensors such that
\begin{enumerate}[label=\textup{(V\arabic*)}]
\item $g$ is a spectral point: monotone for $\restr_\C$, additive, multiplicative, $g(\unit1)=1$;
\item $g(s)\le w(s)$ for every complex $V$-tensor $s$;
\item $g(a)=w(a)$ for the tensor $a$ below.
\end{enumerate}
Let $a\ne0$ be an integral $V$-tensor and $a_1,\dots,a_q$ \textup{(}$q\ge0$\textup{)} rational $V$-tensors. If $a\pM a_1\oplus\dots\oplus a_q$, then
\[w(a)\le\sum_{j=1}^qw(a_j).\]
\end{theorem}

In particular $a\pM0$ is impossible for $a\ne0$. In \cref{thm:transfer} condition (V3) is supplied by joint irreducibility.

\subsubsection*{Two lemmas}

\begin{lemma}[Pigeonhole on the cube]\label{lem:S}
Let $\psi_1,\dots,\psi_M\colon\Q^N\to\Q$ be linear forms that take integer values on $\{0,1\}^N$ with $|\psi_\mu|\le\beta$ there. Then there is a subspace $Y\subseteq\bigcap_\mu\ker\psi_\mu$ spanned by vectors of $\{-1,0,1\}^N$ with
\[\dim Y\ge N-M\log_2(2\beta+1).\]
\end{lemma}

\begin{proof}
The map $x\mapsto(\psi_\mu(x))_\mu$ sends $\{0,1\}^N$ into $[-\beta,\beta]^M\cap\Z^M$, so some fiber $F$ has $|F|\ge2^N/(2\beta+1)^M$.

Fix $x_0\in F$, let $D:=\{x-x_0\mid x\in F\}\subseteq\{-1,0,1\}^N\cap\bigcap\ker\psi_\mu$ and $Y:=\Span D$. If $\dim Y=r$, choose $r$ coordinates on which $Y$ projects injectively; the points of $\{0,1\}^N-x_0$ have two possible values in each coordinate, so $Y$ contains at most $2^r$ of them, and $|D|=|F|$ gives $2^r\ge2^N/(2\beta+1)^M$.
\end{proof}

\begin{lemma}[Transposed projectors]\label{lem:G}
For $i\in I$ let $Y_i\subseteq\Q^{d_i^n}$ be a subspace, $p_i$ a rational projector with image $Y_i^\perp$ \textup{(}annihilator for the standard pairing\textup{)}; for $i\notin I$ put $Y_i:=\Q^{d_i^n}$, $p_i:=0$. Put $W_i:=\im(1-p_i)$ for all $i$. Let $Y_0\subseteq\bigotimes_{i\in S_0}Y_i$ be a subspace and $e_0:=\dim\bigotimes_{i\in S_0}Y_i-\dim Y_0$. If $x\in\bigotimes_{v\in V}\Q^{d_v^n}$ satisfies
\[x(\dots,y_v,\dots,y_0)=0\qquad\text{for all }y_v\in Y_v\ \textup{(}v\notin S_0\textup{)}\text{ and }y_0\in Y_0,\]
then $r:=(\bigotimes_{v\in V}(1-p_v))x$ satisfies $R_{S_0}(r)\le e_0$.
\end{lemma}

\begin{proof}
The map $(1-p_i)^\top$ is idempotent with image $(\ker(1-p_i))^\perp=(\im p_i)^\perp=Y_i$, so it is the identity on $Y_i$.

For a functional $\psi$ on the legs $V\setminus S_0$ put $z_\psi:=r(\psi,\cdot)\in\bigotimes_{S_0}\Q^{d_i^n}$, so that $\supp_{S_0}(r)=\Span\{z_\psi\}$. With $\psi':=(\bigotimes_{v\notin S_0}(1-p_v)^\top)\psi\in\bigotimes_{v\notin S_0}Y_v$ we have
\[z_\psi=\left(\bigotimes_{i\in S_0}(1-p_i)\right)x(\psi',\cdot)\in\bigotimes_{S_0}W_i,\]
and for $y_0\in Y_0$,
\[\langle y_0,z_\psi\rangle=\big\langle(\textstyle\bigotimes_{S_0}(1-p_i)^\top)y_0,\,x(\psi',\cdot)\big\rangle=\langle y_0,x(\psi',\cdot)\rangle=x(\psi',y_0)=0,\]
by the multilinear extension of the hypothesis. Hence $\supp_{S_0}(r)\subseteq(\bigotimes_{S_0}W_i)\cap Y_0^\perp$.

The pairing $W_i\times Y_i$ is non-degenerate ($W_i$ is a complement of $Y_i^\perp$, and $w\in W_i$ annihilating $Y_i$ lies in $Y_i^\perp\cap W_i=0$), so the pairing $\bigotimes W_i\times\bigotimes Y_i$ is non-degenerate and the annihilator of $Y_0$ inside $\bigotimes W_i$ has dimension $\dim\bigotimes Y_i-\dim Y_0=e_0$.
\end{proof}

\subsubsection*{Proof of \cref{thm:K}}\label{sec:proofK}

\emph{The case $q=0$.} Suppose $a\pM0$ and let $\kappa:=\max(1,\|a\|_\infty)$. Choose $c$ with $2^c>\kappa$. For large $n$ we have $a^{\otimes n}=G+L$ with $G\in2^{cn}\Z$ and $|L|\le2^{-cn}<1$ entrywise. Then $L=a^{\otimes n}-G$ is integral, so $L=0$, and every entry of $a^{\otimes n}$ is a multiple of $2^{cn}$ of absolute value at most $\kappa^n<2^{cn}$. Hence $a^{\otimes n}=0$ and $a=0$, a contradiction. From now on $q\ge1$.

Suppose $\sum_jw(a_j)<w(a)$ and choose $\eta>0$ with
\[\sum_jw(a_j)\le2^{-\eta}w(a)\]
($w(a)>0$ because $a\ne0$).

\emph{(a) Representatives and constants.} Let $a\in\bigotimes_v\Z^{d_v}$, $d:=\prod_vd_v$, $\kappa:=\max(1,\|a\|_\infty)$, $a_j\in\bigotimes_v\Q^{e_{j,v}}$, $e:=\max_{j,v}\max(1,e_{j,v})$ and $s:=\bigoplus_ja_j$.

For every $j$ and every node $X\in\Xn$ fix an \emph{integral} basis $\beta_{j,X}$ of $\supp_X(a_j)\subseteq\bigotimes_{v\in X}\Q^{e_{j,v}}$ and let $h:=\max(1,\text{largest absolute value of an entry of a basis vector})$.

\emph{(b) Grouping \textup{\cite[Lemma~2.9]{VZ-2611}}.} For a word $J=(j_1,\dots,j_n)\in[q]^n$ let $a_J:=a_{j_1}\otimes\dots\otimes a_{j_n}$. The power $s^{\otimes n}$ is literally the direct sum $\bigoplus_Ja_J$, with $a_J$ placed in the block $\prod_t[e_{j_t,v}]$ of the alphabet $(\bigsqcup_j[e_{j,v}])^n$.

By multiplicativity $R_X(a_J)=\prod_tR_X(a_{j_t})$ and $w(a_J)=\prod_tw(a_{j_t})$. Put $\rho_X(J):=R_X(a_J)/R_X(a)^n$ and let $X(J)\in\Xn$ be a node minimizing $\rho_X(J)$ (ties broken by a fixed order). Since $\min_X\rho_X(J)=\prod_X(\min)^{\theta_X}\le\prod_X\rho_X(J)^{\theta_X}=w(a_J)/w(a)^n$,
\begin{equation}\label{eq:grouping}
\sum_{J:X(J)=X}R_X(a_J)\le R_X(a)^n\sum_J\min_{X'}\rho_{X'}(J)\le R_X(a)^n\left(\frac{\sum_jw(a_j)}{w(a)}\right)^n\le2^{-\eta n}R_X(a)^n .
\end{equation}

\emph{(c) Parameters and certificate.} Put $\varepsilon:=\eta/2$ and let $c\ge1$ be the least integer with $2^c\ge2d^2\kappa$; \emph{$c$ depends on $a$ only}. Apply \cref{def:pM} at $(\varepsilon,c)$ and obtain $K,N_0$. For $n\ge N_0$,
\[a^{\otimes n}=P+G+L,\qquad P:=\sum_{\ell<\mu}\sum_Jx_{\ell,J},\qquad x_{\ell,J}:=\left(\bigotimes_vM_{\ell,v}\right)a_J,\]
with $\mu\le2^{\varepsilon n}$, entries of $M_{\ell,v}$ of height at most $Kn$ (so $2^{Kn}M_{\ell,v}$ is an integer matrix with entries at most $2^{2Kn}$), $G\in2^{cn}\Z$, $|L|\le2^{-cn}$; here $(\bigotimes_vM_{\ell,v})a_J$ means the columns of $M_{\ell,v}$ restricted to the block of $J$. Put
\[\lambda:=2mK+2\log_2d+m\log_2e+\log_2h+2,\]
which depends on $K$ and the fixed data only.

\emph{(d) Killing the leaves.} For $i\in I$ let
\[U_i:=\sum_{\ell<\mu}\ \sum_{J:X(J)=\{i\}}M_{\ell,i}\big(\supp_i(a_J)\big)\subseteq\Q^{d_i^n}.\]

Since $\supp_i(a_J)=\bigotimes_t\supp_i(a_{j_t})$ is spanned by the product basis $\bigotimes_t\beta^{(\iota_t)}_{j_t,i}$ (integral, entries at most $h^n$, $R_i(a_J)$ vectors), $U_i$ is spanned by integer vectors $u=2^{Kn}M_{\ell,i}(\bigotimes_t\beta)$ with $\|u\|_\infty\le e^nh^n2^{2Kn}$, and their number is
\[M_i\le\mu\sum_{X(J)=\{i\}}R_i(a_J)\le2^{(\varepsilon-\eta)n}R_i(a)^n=2^{-\eta n/2}R_i(a)^n\]
by \eqref{eq:grouping}.

The forms $\psi_u(x):=\langle x,u\rangle$ are integer-valued on $\{0,1\}^{d_i^n}$ with $|\psi_u|\le d_i^ne^nh^n2^{2Kn}=:\beta_i$, and $\log_2(2\beta_i+1)\le\lambda n$. \Cref{lem:S} gives a set $\mathfrak{S}_i$ of vectors in $\{-1,0,1\}^{d_i^n}$ spanning a subspace $Y_i\subseteq U_i^\perp$ with
\[\codim Y_i\le M_i\lambda n\le2^{-\eta n/2}\lambda n\,R_i(a)^n .\]

Extract a basis $\mathfrak B_i\subseteq\mathfrak{S}_i$ of $Y_i$. For $i\notin I$ put $Y_i:=\Q^{d_i^n}$ with the standard basis $\mathfrak B_i$.

\emph{(e) Test vectors at the node $S_0$, inside $\bigotimes Y_i$.} This step is needed only if $\theta_0>0$. If $\theta_0=0$, we omit it and put $S_0:=\emptyset$, $D_0:=1$, $Y_0:=\Q$ and $\mathfrak S_0:=\{1\}$ below, so that $y_0$ is a scalar factor. Let $\theta_0>0$. Take as variable space $\bigotimes_{i\in S_0}Y_i$. The vectors $y_\iota:=\bigotimes_{i\in S_0}y_{i,\iota_i}$ with $y_{i,\iota_i}\in\mathfrak B_i$ form a basis of $\bigotimes Y_i$ with entries in $\{-1,0,1\}$.

Let $D_0:=\prod_{S_0}\dim Y_i\le\prod_{S_0}d_i^n$ and let $\Lambda\colon\Q^{D_0}\to\bigotimes Y_i$, $\Lambda c:=\sum_\iota c_\iota y_\iota$; $\Lambda$ is injective, $\Lambda(\{0,1\}^{D_0})$ consists of integer vectors, $\|\Lambda c\|_\infty\le D_0$ and $\|\Lambda c\|_1\le D_0\prod_{S_0}d_i^n$. The constraints are
\[U_0:=\sum_{\ell<\mu}\ \sum_{J:X(J)=S_0}\left(\bigotimes_{i\in S_0}M_{\ell,i}\right)\big(\supp_{S_0}(a_J)\big)\subseteq\bigotimes_{S_0}\Q^{d_i^n},\]
spanned by the integer vectors $u=2^{|S_0|Kn}(\bigotimes_{S_0}M_{\ell,i})(\text{product basis vector})$ with $\|u\|_\infty\le e^{|S_0|n}h^n2^{2|S_0|Kn}$, in number
\[M_0\le\mu\sum_{X(J)=S_0}R_{S_0}(a_J)\le2^{-\eta n/2}R_{S_0}(a)^n\]
by \eqref{eq:grouping}.

The forms $\psi_u(c):=\langle\Lambda c,u\rangle$ are integer-valued on $\{0,1\}^{D_0}$ with
\[|\psi_u(c)|\le D_0\prod_{S_0}d_i^n\cdot e^{|S_0|n}h^n2^{2|S_0|Kn}=:\beta_0\le d^{2n}e^{mn}h^n2^{2mKn},\]
and $\log_2(2\beta_0+1)\le\lambda n$.

\Cref{lem:S} with $N=D_0$ and $M=M_0$ gives $Z\subseteq\bigcap_u\ker\psi_u$ spanned by vectors of $\{-1,0,1\}^{D_0}$ with $\dim Z\ge D_0-M_0\lambda n$. Put $Y_0:=\Lambda(Z)\subseteq(\bigotimes_{S_0}Y_i)\cap U_0^\perp$; then
\[e_0:=\dim\textstyle\bigotimes Y_i-\dim Y_0=D_0-\dim Z\le M_0\lambda n\le2^{-\eta n/2}\lambda n\,R_{S_0}(a)^n,\]
and the spanning set $\mathfrak{S}_0:=\Lambda(\{-1,0,1\}\text{-vectors spanning }Z)$ consists of integer vectors with $\|\cdot\|_\infty\le D_0$; their entries need not lie in $\{-1,0,1\}$.

The number $D_0$ of variables, which can exceed $R_{S_0}(a)^n$ exponentially, enters this bound only through the logarithm of the range. For this it is essential that the test vectors are sought inside $\bigotimes_{S_0}Y_i$: imposing the leaf conditions inside $\bigotimes_{S_0}\Q^{d_i^n}$ would cost $R_i(a)^n\prod_{i'\in S_0\setminus\{i\}}d_{i'}^n$ constraints for each $i$.

\emph{(f) The main part is killed.} Let $\varphi:=(\bigotimes_{v\notin S_0}y_v)\otimes y_0$ with $y_v\in Y_v$, $y_0\in Y_0$. Then $\varphi(x_{\ell,J})=0$ for all $\ell,J$: the $v$-support of $x=x_{\ell,J}$ lies in $M_{\ell,v}(\supp_va_J)$ and its $S_0$-support in $(\bigotimes_{S_0}M_{\ell,i})(\supp_{S_0}a_J)$.

If $X(J)=\{i\}$ with $i\notin S_0$, then $\supp_i(x)\subseteq U_i$ and $y_i\in Y_i\subseteq U_i^\perp$, so contracting leg $i$ gives $0$. If $X(J)=\{i\}$ with $i\in S_0$, then $x\in U_i\otimes(\text{other legs})$ and $y_0\in Y_i\otimes\bigotimes_{S_0\setminus i}\Q^{d^n}$ with $Y_i\perp U_i$, so contracting the legs of $S_0$ gives $0$. If $X(J)=S_0$, then $\supp_{S_0}(x)\subseteq U_0\perp y_0$.

Since $X(J)\in\Xn$, the cases are exhaustive and $\varphi(P)=0$.

\emph{(g) The demand survives.} We claim: for $n\ge\max(N_0,n_1)$, with $n_1$ defined below, there are $y_v\in\mathfrak B_v$ ($v\notin S_0$) and $y_0\in\mathfrak{S}_0$ with $\varphi(a^{\otimes n})\ne0$.

Suppose not. Since $\mathfrak B_v$ and $\mathfrak{S}_0$ span $Y_v$ and $Y_0$, multilinearity gives $a^{\otimes n}(\dots,y_v,\dots,y_0)=0$ for all $y_v\in Y_v$, $y_0\in Y_0$.

For $i\in I$ take a rational projector $p_i$ with image $Y_i^\perp$ ($Y_i$ is spanned by rational vectors, so $Y_i^\perp$ is rational; choose a complement). Order $I=\{i_1,\dots,i_{|I|}\}$ and put
\[t_{i_u}:=\left(p_{i_u}\prod_{u'<u}(1-p_{i_{u'}})\right)a^{\otimes n},\qquad r:=\left(\prod_u(1-p_{i_u})\right)a^{\otimes n},\]
each operator acting on its own leg, so that they commute. Since
\[\prod_u(1-p_u)+\sum_up_u\prod_{u'<u}(1-p_{u'})=1,\]
we have $a^{\otimes n}=\sum_ut_{i_u}+r$. If $\theta_0>0$, write $t_{S_0}:=r$. If $\theta_0=0$, then $r=0$: for every functional $\psi$ on $\bigotimes_v\Q^{d_v^n}$, $r(\psi)=a^{\otimes n}\big((\bigotimes_v(1-p_v)^\top)\psi\big)$ with $p_v:=0$ for $v\notin I$, and $(\bigotimes_v(1-p_v)^\top)\psi\in\bigotimes_vY_v$, on which $a^{\otimes n}$ vanishes. In both cases $a^{\otimes n}=\sum_{X\in\Xn}t_X$, a decomposition into rational tensors.

Every piece is of the form $(\bigotimes_vA_v)a^{\otimes n}$ with single-leg operators $A_v$, so for every node $Y\in\Xn$, $R_Y(t_X)\le R_Y(a^{\otimes n})=R_Y(a)^n$ (local maps multiply the flattening matrix on the left and right).

\emph{No projector is applied at $S_0$}: a non-local map can raise the rank at a leaf, as the swap of two legs raises $R_A$ from $1$ to the full dimension.

For the leaves, $\supp_i(t_i)\subseteq\im p_i=Y_i^\perp$ gives
\[R_i(t_i)\le\codim Y_i\le2^{-\eta n/2}\lambda nR_i(a)^n;\]
for the node $S_0$, if present, \cref{lem:G} with $x=a^{\otimes n}$ gives
\[R_{S_0}(r)\le e_0\le2^{-\eta n/2}\lambda nR_{S_0}(a)^n.\]

Now $a^{\otimes n}=\sum_Xt_X\restr_\Z\bigoplus_Xt_X$ (\cref{lem:sum-dsum}); by (V1) $g$ is monotone for $\restr_\C$, hence for $\restr_\Z$, additive and multiplicative, by (V3) $g(a^{\otimes n})=g(a)^n=w(a)^n$, and by (V2) $g(t_X)\le w(t_X)$. Hence
\begin{align*}
w(a)^n\le\sum_Xg(t_X)\le\sum_Xw(t_X)&=\sum_X\prod_YR_Y(t_X)^{\theta_Y}\le\sum_X\left(\frac{R_X(t_X)}{R_X(a)^n}\right)^{\theta_X}\prod_YR_Y(a)^{n\theta_Y}\\
&\le\left(\sum_X(\lambda n2^{-\eta n/2})^{\theta_X}\right)w(a)^n,
\end{align*}
using $R_Y(t_X)\le R_Y(a)^n$ for $Y\ne X$ and the bounds just proved for $Y=X$.

Since $\theta_X>0$, each term tends to $0$; let $n_1=n_1(\lambda,\eta,(\theta_X),|\Xn|)$ be such that $\sum_X(\lambda n2^{-\eta n/2})^{\theta_X}<1$ for $n\ge n_1$. Then $w(a)^n<w(a)^n$, a contradiction.

\emph{(h) Integrality.} Let $n\ge\max(N_0,n_1)$ and take $\varphi$ from (g). It is an integer vector with
\[\|\varphi\|_1\le\prod_{v\notin S_0}d_v^n\cdot D_0\prod_{S_0}d_i^n\le d^{2n}.\]

Since $a$ is integral, $N_a:=\varphi(a^{\otimes n})\in\Z\setminus\{0\}$ with $|N_a|\le d^{2n}\kappa^n<2^{cn}$. Also
\[\varphi(P)=0,\qquad\varphi(G)\in2^{cn}\Z\qquad\text{and}\qquad|\varphi(L)|\le d^{2n}2^{-cn}\le2^{-n}<1.\]

So $\varphi(L)=N_a-\varphi(G)$ is an integer of absolute value less than $1$, hence $0$, and $N_a=\varphi(G)\in2^{cn}\Z\setminus\{0\}$ gives $|N_a|\ge2^{cn}$. This contradicts $|N_a|<2^{cn}$ and proves \cref{thm:K}. \qed

\subsubsection*{Quantifiers and the dependence of the constants}\label{sec:quantifiers}

The order of choices is the one prescribed by \cref{def:pM}: $\eta$ (the margin of the contradiction) depends on $a,a_j,\theta$; $\varepsilon=\eta/2$; $c$ depends on $a$ only; then $K,N_0$ are returned by \cref{def:pM} at $(\varepsilon,c)$; then $\lambda$ depends on $K$ and the fixed data; then $n_1$ on $\lambda,\eta,\theta$; finally $n\ge\max(N_0,n_1)$, after which the certificate, the grouping, the spaces $U,Y,Z$ and the functional $\varphi$ are chosen.

In particular $c$ is chosen before $K$, and $K$ enters only the polynomial factor $\lambda n$ in the codimension bounds; the numbers $M_X\le2^{-\eta n/2}R_X(a)^n$ of constraints do not depend on $K$. Hence the bound $\sum_X(\lambda n2^{-\eta n/2})^{\theta_X}$ of step (g) tends to $0$ whatever the value of $K$.

\subsection{Transfer}\label{sec:transfer}

\begin{theorem}[Transfer]\label{thm:transfer}
Let $V$ be a set of $m\ge2$ legs, let $\Xn$ and $w$ be as in \cref{sec:covering}, and let $g\in\DC{V}$ satisfy \textup{(V1)}, \textup{(V2)} and \textup{(V3$'$)}: $g(a)=w(a)$ for every $a\in\IrrQ_V$. Then for all rational $V$-tensors $S,T$, $S\pM T$ implies $g(S)\le g(T)$.
\end{theorem}

\begin{proof}
Let $D_S\ge1$ be a common denominator of the entries of $S$. By \cref{lem:pM-elementary}(ii) with $A_v=D_S\cdot\mathrm{Id}$ on one leg, $D_SS\pM T$, and $g(D_SS)=g(S)$ since $D_SS\cong S$. So we may assume $S$ integral.

Fix $n\ge1$ and apply \cref{lem:Qdecomp} to $S$ and to $T$:
\[S^{\otimes n}=\sum_{i=1}^{r_n}b_i,\qquad T^{\otimes n}=\sum_{J=1}^{q_n}a_J,\]
counting the nonzero pieces only, with $r_n\le\prod_v(n+1)^{d_v(S)^2}$ and $q_n\le\prod_v(n+1)^{d_v(T)^2}$; here $b_i,a_J\in\IrrQ_V$ and $a_J\restr_\Q T^{\otimes n}$.

Let $D$ be a common denominator of the projectors on the $S$ side and put $b'_i:=D^mb_i=(\bigotimes_vDp^{(v)}_{j_v})S^{\otimes n}$, an integral restriction of $S^{\otimes n}$ by integral matrices. Also $T^{\otimes n}=\sum_Ja_J=(\bigotimes_v\sigma_v)(\bigoplus_Ja_J)$ is an integral restriction of $\bigoplus_Ja_J$ (\cref{lem:sum-dsum}).

By \cref{lem:pM-elementary}(i), $S^{\otimes n}\pM T^{\otimes n}$, and by \cref{lem:pM-elementary}(ii),
\[b'_i\pM\bigoplus_Ja_J\qquad(1\le i\le r_n).\]
The tensor $b'_i\ne0$ is integral and $b'_i\cong b_i\in\IrrQ_V$, so $g(b'_i)=g(b_i)=w(b_i)=w(b'_i)$ by (V3$'$) and the scale invariance of ranks.

\Cref{thm:K} with demand $b'_i$ and supplies $a_J$ gives $w(b_i)=w(b'_i)\le\sum_Jw(a_J)$.

On the other hand $S^{\otimes n}=\sum_ib_i\restr_\Z\bigoplus_ib_i$ and (V1) give
\[g(S)^n=g(S^{\otimes n})\le\sum_ig(b_i)=\sum_iw(b_i)\]
(this is also \cref{thm:VZ24}(ii)), while $a_J\in\IrrQ_V$ and $a_J\restr_\Q T^{\otimes n}$ give
\[\sum_Jw(a_J)=\sum_Jg(a_J)\le q_ng(T^{\otimes n})=q_ng(T)^n.\]
Altogether
\[g(S)^n\le\sum_iw(b_i)\le r_n\sum_Jw(a_J)\le r_nq_n\,g(T)^n .\]
Since $r_nq_n$ is polynomial in $n$, taking $n$-th roots and letting $n\to\infty$ gives $g(S)\le g(T)$.

(If $T=0$ then $q_n=0$, \cref{thm:K} with $q=0$ gives $b_i=0$ for all $i$, so $S=0$.)
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:M}}{the modularity theorem}}\label{sec:proofM}

\begin{proof}[Proof of \cref{thm:M}]
(a) is \cref{prop:construction} with \cref{def:Fw}.

(b) Let $S\pM T$. By \cref{lem:pM-elementary}(iii), $\merge_pS\pM\merge_pT$ as rational $p$-tensors. By \cref{prop:construction}, $g=F_{\wP}$ satisfies (V1), (V2) and (V3$'$): the complexification of an element of $\IrrQ_p$ lies in $\Irr_p$, and the value of $\wP$ does not depend on the field. \Cref{thm:transfer} in the semiring $\Sc_{\C,p}$ with the nodes $\Xn$ of \cref{sec:merge} gives
\[\Fw(S)=g(\merge_pS)\le g(\merge_pT)=\Fw(T).\qedhere\]
\end{proof}

\begin{remark}[Flattening ranks]\label{rem:flattening}
For $\cB=\{b\}$ and $\theta=\delta_b$ one has $\wt=R_b$ and $\Fw=R_b$, and \cref{thm:M} says that $R_b$ is monotone for $\pM$, a statement of \cite[Lemma~5.2]{OAI-ATG} and \cite[\texttt{flatten\_rank\_le}]{Gehring-RTR}. In this case the proof of \cref{thm:K} reduces to step (d) and the case $r=0$ of step (g).
\end{remark}

\subsection{Identification with the laminar quantum functional and the four-leg corollary}\label{sec:identification}

\begin{corollary}[Identification]\label{cor:identification}
In the setting of \cref{thm:M}, $\Fw=\Fth$. Consequently, for every laminar $\cB$ and every $\theta\in\Pd(\cB)$ with $\supp\theta\in\cC$, the laminar quantum functional $\Fth$ is monotone for $\pM$ on rational $k$-tensors.
\end{corollary}

\begin{proof}
(1) $\Fth=F^{\theta^p}\circ\merge_p$ by \eqref{eq:Fth-merge}, where $F^{\theta^p}$ is the upper functional (\cref{def:upperQF}) of the laminar family $\cB^p=\{b^p\mid b\in\cB\}$ of bipartitions of the parts, with weight $\theta^p(b^p)=\theta(b)$ (\cref{sec:qf-grouping}); every side of every $b\in\cB$ is a union of parts (\cref{def:pB}).

(2) By \cite[Thm.~6.8]{VZ-2611} applied to $\cB^p$, $F^{\theta^p}\in\DC{p}$ and $F^{\theta^p}$ is the largest element of $\DC{p}$ dominated by $\wP$.

(3) $F_{\wP}\in\DC{p}$ and $F_{\wP}\le\wP$ (\cref{prop:construction}), so $F_{\wP}\le F^{\theta^p}$ by (2).

(4) $F^{\theta^p}\le\wP=F_{\wP}$ on $\Irr_p$, so $F^{\theta^p}\le F_{\wP}$ by \cref{thm:VZ24}(iv).

Hence $F^{\theta^p}=F_{\wP}$, and composing with $\merge_p$ gives $\Fth=\Fw$.

For the consequence: dropping the cuts with $\theta(b)=0$ does not change $\Fth$ (since $\sum_\lambda P^b_\lambda=\mathrm{Id}$ and the projectors commute, for any fixed choice of the other $\lambda$'s some $\lambda_b$ keeps the vector nonzero; see \cite[proof of Cor.~6.12]{VZ-2611}); now apply \cref{thm:M}(b) to $\supp\theta$.
\end{proof}

\begin{proof}[Proof of \cref{cor:fourlegs}]
The family $\supp\theta$ is laminar, so it lies in $\cC$ by \cref{lem:fourlegs}; apply \cref{cor:identification}.
\end{proof}

For $\emptyset\ne S\subseteq V$ let $u_S$ be the $V$-tensor with alphabet $\{1,2\}$ on the legs of $S$ and alphabets of size $1$ on the other legs, with $u_S(x)=1$ if $x_v$ is the same for all $v\in S$ and $u_S(x)=0$ otherwise: the unit tensor $\unit2$ placed on the legs of $S$ (for $|S|=2$ this is the wire $\Wire{S}{2}$ of \cref{ex:wire}). A cut \emph{splits} $S$ if both of its sides meet $S$. For a set $A$ of cuts we write $\theta(A):=\sum_{b\in A}\theta(b)$, with $\theta(b):=0$ for $b\notin\cB$.

\begin{lemma}[Recognition]\label{lem:recognition}
Let $\cB,\cB'\subseteq\bipart(V)$ be laminar, $\theta\in\Pd(\cB)$ and $\eta\in\Pd(\cB')$. If $\Fth=F^\eta$, then $\theta=\eta$ as functions on $\bipart(V)$.
\end{lemma}

This is the recognition principle of \cite[Lemma~4.16]{BCFLN-2604}; the proof below uses only the values on the tensors $u_S$.

\begin{proof}
Let $b=\{X,V\setminus X\}$. If $b$ splits $S$, the $X$-flattening of $u_S$ has rank $2$ and, with the standard inner products, the marginal $\rho_X(u_S)$ has spectrum $(\frac12,\frac12)$; otherwise $S$ lies in one side of $b$, $u_S$ is a product across $b$, the rank is $1$ and the marginal is a rank-one projector. Hence
\[H_\theta(u_S)=\theta\left\{b\biggm| b\text{ splits }S\right\}=\log\wt(u_S),\]
and \cref{lem:Fth-le-w} together with $\Flo(u_S)\ge2^{H_\theta(u_S)}$ (take the identity maps in \cref{def:lowerQF}) gives
\[\Fth(u_S)=2^{\theta\{b\,\mid\,b\text{ splits }S\}}.\]

So the function $g_\theta(S):=1-\theta\{b\mid b\text{ splits }S\}$ on the nonempty subsets $S$ of $V$ is determined by $\Fth$ (for $S=V$ every cut splits $S$ and $g_\theta(V)=0$, since $\theta$ is a probability distribution).

Put $f_\theta(X):=\theta(\{X,V\setminus X\})$ for $\emptyset\ne X\subsetneq V$ and $f_\theta(V):=0$. A cut does not split $S\ne\emptyset$ exactly when $S$ is contained in one of its sides, and at most one side contains $S$, so
\[g_\theta(S)=\sum_{S\subseteq X\subseteq V}f_\theta(X)\qquad(\emptyset\ne S\subseteq V),\]
the case $S=V$ holding since both sides vanish.

M\"obius inversion on the subsets of $V$ gives
\[f_\theta(X)=\sum_{X\subseteq Y\subseteq V}(-1)^{|Y\setminus X|}g_\theta(Y),\]
so $f_\theta$, hence $\theta$, is determined by $\Fth$. The same applies to $\eta$, and $\Fth=F^\eta$ gives $\theta=\eta$.
\end{proof}

\begin{proposition}[Families without internal cuts]\label{prop:nointernal}
Let $\cB\subseteq\bipart([k])$ be laminar and $\theta\in\Pd(\cB)$. If $\supp\theta$ has no internal cut, then
\[\Fth=F^{\theta'}\circ\merge_{p}\]
with $p=p(\supp\theta)$ and $\theta'$ a weight on the singleton cuts of the $p$-tensors, that is, $\Fth$ is a grouped singleton quantum functional. Conversely, if $\Fth=F^{\eta}\circ\merge_\pi$ for a set partition $\pi$ of $[k]$ with $|\pi|\ge2$ and $\eta\in\Pd(\pi)$, then $\supp\theta$ has no internal cut.
\end{proposition}

\begin{proof}
Replace $\cB$ by $\supp\theta$ (\cref{cor:identification}). If every $b\in\cB$ is $p$-singleton, choose for each $b$ the side $P_b$ that is a part of $p$; the $P_b$ are distinct (\cref{sec:merge}), so $\cB^p$ is a family of singleton cuts of the $p$-tensors, and $\Fth=F^{\theta^p}\circ\merge_p$ by \eqref{eq:Fth-merge}, with $\theta'(P_b|\text{rest}):=\theta(b)$.

Conversely, $F^\eta\circ\merge_\pi=F^{\tilde\eta}$ for the weight $\tilde\eta$ on the laminar family $\{\{P,[k]\setminus P\}\mid P\in\pi\}$ with $\tilde\eta(P|\text{rest})=\eta(P)$ (\cref{lem:grouped}; if $|\pi|=2$ the two cuts coincide and the weights add).

By \cref{lem:recognition}, $\theta=\tilde\eta$, and every cut $P|\text{rest}$ of $\supp\tilde\eta$ has the side $P$ as a part of $p(\supp\tilde\eta)$: no cut is internal.
\end{proof}

%% file: sections/sec8_separation.tex
\section{Separation from the comparison family}\label{sec:separation}

This section shows that, for one explicit pair of integral tensors, the point $\Fth$ of the uniform weight on $\Bmax$ detects $S\not\pM T$ and none of the points of the comparison family $\Kfam$ of \cref{def:K} does.

\subsection{Wires and shadows}\label{sec:shadows}

In this section $k=4$ with legs $A,B,C,D$. Let $\Epairs:=(AB,CD,AC,AD,BC,BD)$ be the ordered set of the six pairs of legs. For a pair $e=uv$ and $m\ge1$ let $\Wire{e}{m}$ be the wire of \cref{ex:wire}, the graph tensor of the single edge $e$.

\begin{definition}[Shadow]\label{def:shadow}
A function $f$ on rational $4$-tensors \emph{has shadow} $\alpha_f\in\R^{\Epairs}$ if $f(\Wire{e}{m})=m^{\alpha_f(e)}$ for every $e\in\Epairs$ and every $m\ge1$.
\end{definition}

The shadow of a spectral point over $\Q$ lies in $[0,1]^{\Epairs}$, since $\unit1\restr\Wire{e}{m}\restr\unit m$. For a laminar $\theta$ the shadow of $\res\Fth$ is $\alpha_\theta(uv)=\sum_{b\text{ separates }u,v}\theta(b)$ (\cref{ex:wire}).

\subsection{The comparison family}\label{sec:comparison}

\begin{definition}[The comparison family $\Kfam$]\label{def:K}
$\Kfam$ is the set of the following functions on rational $4$-tensors. Each of them is a spectral point over $\Q$, has a shadow, given on the right, and is monotone for $\pM$ on integral $4$-tensors by the cited source; the points of \textup{(K1)}--\textup{(K3)} are monotone for $\pM$ on all rational $4$-tensors.
\begin{enumerate}[label=\textup{(K\arabic*)},leftmargin=*]
\item The seven flattening ranks $R_b$ \cite[Lemma~5.2]{OAI-ATG}, \cite[\texttt{flatten\_rank\_le}]{Gehring-RTR}; shadow $\delta_b\in\{0,1\}^{\Epairs}$, $\delta_b(uv)=1$ if $b$ separates $u$ from $v$.
\item The singleton quantum functionals $\res\Fth$, $\theta\in\Pd([4])$ \cite[Cor.~3.31]{CVZ-2018}, \cite[Thm.~5.4]{VZ-2611}, monotone for $\pM$ because they coincide with the regularized upper support functionals \cite{CVZ-2018,SDW-2601}, which are monotone by \cite[\texttt{rational\_rate\_mono}]{Gehring-RTR}; shadow $\alpha(uv)=\theta_u+\theta_v$.
\item The grouped singleton functionals $\res\Fth\circ\merge_\pi$ for a set partition $\pi$ of $[4]$ with at least two parts and $\theta\in\Pd(\pi)$, monotone for $\pM$ by \textup{(K2)} and \cref{lem:pM-elementary}(iii); shadow $\alpha(uv)=0$ if $u,v$ lie in the same part and $\theta_{[u]}+\theta_{[v]}$ otherwise.
\item The points $R_y$ of a modular flat placed at a non-constant $y\colon\{A,B,C,D\}\to\R^2$ \cite[Def.~3.1, Thm.~3.9, Def.~4.4, Cor.~4.5]{Eto-ITK}, whose existence is Alp\"oge's theorem \cite[modules \texttt{P.M19771}, \texttt{P.M44547}]{ALP-LEAN}, \cite[Thm.~F.1 and the text following it]{Eto-ITK}; shadow $\alpha(uv)=|y_u-y_v|/\mathrm{mw}(y)$, where $\mathrm{mw}(y)$ is half the perimeter of the convex hull, positive since $y$ is not constant \cite[Thm.~3.4, Lemma~A.1]{Eto-ITK}. For a set partition $\pi$ of $[4]$ with at least two parts we include the points $R_y\circ\merge_\pi$ with $y$ a non-constant placement of the parts.
\item The points of the modular spectral $d$-flats of \cite[Thm.~5.8, Cor.~5.9]{OAI-ATG} placed at a non-constant $y\colon\{A,B,C,D\}\to\R^d$, $d\ge1$; by the flat diagonal law \cite[Thm.~4.2]{OAI-ATG} their shadow is $\alpha(uv)=|y_u-y_v|/V_1(y)$, where $V_1(y)$ is the normalized mean width (first intrinsic volume) of the convex hull of the four points; and likewise their compositions with $\merge_\pi$.
\end{enumerate}
\end{definition}

Four points span at most three dimensions, so (K5) with $d\ge3$ gives one set of shadows,
\[\left\{\alpha\in\R^{\Epairs}_{\ge0}\biggm| \alpha\text{ Euclidean},\ V_1(\alpha)=1\right\},\]
which contains the shadows of (K4) (planar configurations, where $V_1$ is half the perimeter) and the shadows of (K1) (configurations of two points).

The flats of \cite{Eto-ITK} are log-scale functionals: a flat $F$ satisfies $F(\,\cdot\,;y)=\mathrm{mw}(y)\ln R_y$ with $R_y\in\DQ V$ if $\mathrm{mw}(y)>0$ \cite[Thm.~3.9]{Eto-ITK}, and its modularity is monotonicity for $\pM$ on nonzero integral tensors \cite[Def.~4.4, Cor.~4.5]{Eto-ITK}, which is equivalent to that of the points $R_y$. It extends to rational tensors, since every rational tensor is equivalent under $\restr_\Q$ to an integral one and $\pM$ is a preorder containing $\restr_\Q$ \cite[Lemma~5.2]{OAI-ATG}. The pair of \cref{thm:separation} is integral. Of the points in (K4) and (K5) only the shadow formulas are used below.

The family $\Kfam$ consists of the four-leg points whose modularity is established in the sources. The spectral points of \cite[Prop.~4.3]{BCFLN-2604}, which extend $\Fth$ from a subsemiring of tensors, are not known to be modular. The separation in \cite{BCFLN-2604} of the laminar functionals from the previously known spectral points concerns $\asym$; \cref{thm:separation} concerns $\pM$.

\subsection{The shadow of the uniform weight on \texorpdfstring{$\Bmax$}{B4max}}

\begin{lemma}[The shadow of the uniform weight on $\Bmax$]\label{lem:W4shadow}
Let $\theta$ be the uniform weight $1/5$ on $\Bmax$. Then $\Fw$, and hence $\res\Fth$, has the shadow
\[a^*:=(\tfrac25,\tfrac25,\tfrac35,\tfrac35,\tfrac35,\tfrac35)\qquad\text{on }\Epairs=(AB,CD,AC,AD,BC,BD).\]
\end{lemma}

\begin{proof}
By \cref{ex:wire}, $\Fth(\Wire em)=m^{\alpha_\theta(e)}$, where $\alpha_\theta(e)$ is $\frac15$ times the number of cuts of $\Bmax$ separating the ends of $e$, and $\Fw=\Fth$ by \cref{cor:identification}. The pair $AB$ is separated by $A|BCD$ and $B|ACD$ only, and likewise $CD$ by $C|ABD$ and $D|ABC$; each of the four other pairs is separated by two singleton cuts and by $AB|CD$.
\end{proof}

\subsection{The shadows of \texorpdfstring{$\Kfam$}{K} stay away from \texorpdfstring{$a^*$}{a*}}

\begin{lemma}[The tetrahedron of $a^*$]\label{lem:tetra}
Let $y$ be a configuration of four points in a Euclidean space whose distance vector is proportional to $a^*$. Then $y$ is congruent, up to a scale factor, to
\[A=(-1,0,0),\quad B=(1,0,0),\quad C=(0,-1,\sqrt7),\quad D=(0,1,\sqrt7),\]
a non-degenerate tetrahedron with $|AB|=|CD|=2$ and the four other distances equal to $3$, and
\[V_1(\text{this tetrahedron})=8-\frac{14}{\pi}\arccos\tfrac34\in(4.778,\,4.783).\]
In particular $V_1(y)\ne\tfrac52|AB|$, so $a^*$ is not the shadow of any point of \textup{(K4)} or \textup{(K5)}.
\end{lemma}

\begin{proof}
A distance matrix determines a configuration up to congruence, and the listed points have the listed distances (for instance $|AC|^2=1+1+7$). The Cayley--Menger determinant of the squared distances $(4,4,9,9,9,9)$ equals $896=288\cdot(2\sqrt7/3)^2\ne0$, so the tetrahedron is non-degenerate.

For a three-dimensional convex polytope,
\[V_1=\frac1{2\pi}\sum_e\ell_e(\pi-\vartheta_e),\]
the sum over the edges of length times exterior dihedral angle \cite[(4.23)]{Schneider-2014}.

The interior dihedral angle at $AB$ is the angle between the components of $C-A$ and $D-A$ orthogonal to $AB$, namely $(0,-1,\sqrt7)$ and $(0,1,\sqrt7)$, whose cosine is $6/8=3/4$; by symmetry the same holds at $CD$.

At $AC$ the components of $B-A$ and $D-A$ orthogonal to $C-A=(1,-1,\sqrt7)$ are $\frac19(16,2,-2\sqrt7)$ and $\frac19(2,16,2\sqrt7)$, with inner product $36/81$ and squared norms $288/81$, so the cosine is $1/8$; by symmetry the same holds at $AD,BC,BD$.

With $\tau:=\arccos\frac34$ we have $\cos2\tau=2\cdot\frac9{16}-1=\frac18$, so the four long edges have dihedral angle $2\tau$, and
\[V_1=\frac1{2\pi}\big(2\cdot2(\pi-\tau)+4\cdot3(\pi-2\tau)\big)=8-\frac{14\tau}{\pi}.\]

The Taylor bound $\cos x\ge1-\frac{x^2}2+\frac{x^4}{24}-\frac{x^6}{720}$ at $x=0.722$ gives $\cos(0.722)>0.7504>\frac34$, so $\tau>0.722$, and adding the next term $x^8/40320$ of the series, which gives an upper bound, yields $\cos(0.723)<0.7499<\frac34$, so $\tau<0.723$; hence $4.778<V_1<4.783$.

If $a^*$ were the shadow of a flat point placed at $y$, scaling $y$ so that $|AB|=2$ would give $V_1(y)=|AB|/a^*(AB)=5$, which is excluded.
\end{proof}

\begin{lemma}[Lipschitz bound for $V_1$]\label{lem:lipschitz}
Let $x,y\in\R^{\Epairs}_{\ge0}$ be the distance vectors of two configurations of four points in a Euclidean space. Then
\[|V_1(x)-V_1(y)|\le\frac12\|x-y\|_1.\]
\end{lemma}

\begin{proof}
The squared-distance vectors $x^2,y^2$ (componentwise) are Euclidean distance matrices, and so is $q(t):=(1-t)x^2+ty^2$ for $t\in[0,1]$, the set of Euclidean distance matrices being a convex cone (by \cite[Thm.~1]{Schoenberg-1935} it is defined by the positive semidefiniteness of a quadratic form that is linear in the squared distances); each $q(t)$ is realized by four points in $\R^3$, with Gram matrix depending continuously on $t$, so the configuration and $V_1(t):=V_1(q(t)^{1/2})$ depend continuously on $t$.

The Cayley--Menger determinant of $q(t)$ is a polynomial in $t$ of degree at most $3$; if it vanishes identically, perturb $x$ and $y$ slightly (both sides of the inequality are continuous) so that it does not.

On each of the finitely many open intervals where $q(t)$ is non-degenerate, $V_1(t)=\sum_e\ell_e(t)\gamma_e(t)$ with $\ell_e=q_e^{1/2}$ and $\gamma_e=(\pi-\vartheta_e)/(2\pi)\in[0,\frac12]$, and Schl\"afli's identity $\sum_e\ell_e\,d\vartheta_e=0$ for Euclidean tetrahedra \cite[Appendix]{Regge-1961} gives $dV_1=\sum_e\gamma_e\,d\ell_e$.

Since $q_e(t)$ is affine, $\ell_e(t)$ is monotone, so $\int_0^1|\ell_e'(t)|\,dt=|y_e-x_e|$. Integrating over the non-degenerate intervals and using continuity at the finitely many degenerate parameters,
\[|V_1(1)-V_1(0)|\le\sum_e\frac12|y_e-x_e|.\qedhere\]
\end{proof}

\begin{proposition}[Distance of the shadows of $\Kfam$ from $a^*$]\label{prop:Kaway}
For every $f\in\Kfam$,
\[\|\alpha_f-a^*\|_\infty\ \ge\ \rho_\infty:=0.0144 .\]
More precisely: $\ge\frac25$ for \textup{(K1)}, and for \textup{(K3)} and the merged points of \textup{(K4)}, \textup{(K5)} when $\pi$ has a part with at least two legs; $\ge\frac1{10}$ for \textup{(K2)}, which contains \textup{(K3)} when all parts of $\pi$ are singletons; and $\ge\frac16\cdot2(1-V_1(a^*))>0.0144$ for the unmerged points of \textup{(K4)} and \textup{(K5)}, which contain the merged points when all parts of $\pi$ are singletons.
\end{proposition}

\begin{proof}
(K1): the shadow has entries in $\{0,1\}$ and every entry of $a^*$ lies in $[\frac25,\frac35]$.

(K3) and the merged flats: if $\pi$ has a part containing two legs $u,v$, then $\alpha(uv)=0$ while $a^*(uv)\ge\frac25$; if all parts are singletons, (K3) is (K2) and the merged flats are the unmerged ones.

(K2): $\alpha(AB)+\alpha(CD)=\sum_u\theta_u=1$, whereas $a^*(AB)+a^*(CD)=\frac45$; the two deviations add up to $\frac15$, so one of them is at least $\frac1{10}$.

(K4), (K5): the shadow is $\alpha=x/V_1(x)$ for a Euclidean distance vector $x$, so $\alpha$ is itself a Euclidean distance vector with $V_1(\alpha)=1$ ($V_1$ is homogeneous of degree $1$).

The vector $a^*$ is the distance vector of the tetrahedron of \cref{lem:tetra} scaled by $\frac15$, so $V_1(a^*)=\frac15V_1(\text{tetrahedron})<0.9566$. \Cref{lem:lipschitz} gives
\[\|\alpha-a^*\|_1\ge2|V_1(\alpha)-V_1(a^*)|=2(1-V_1(a^*))>0.0868,\]
and $\|\cdot\|_\infty\ge\frac16\|\cdot\|_1$ on $\R^{\Epairs}$.
\end{proof}

\subsection{A quadratic gadget and the pair}

\begin{lemma}[Quadratic gadget]\label{lem:gadget}
Let $U_1,\dots,U_r$ be nonzero rational $4$-tensors, $a_1,\dots,a_r>0$ rational, and $N\ge1$ an integer such that $2Na_i\in\N$ for all $i$ and $N\sum_ia_i^2\in\N$. Put
\[S_N:=\unit1\oplus\bigoplus_{i=1}^r\unit{2Na_i}\otimes U_i,\qquad T_N:=\unit{N\sum_ia_i^2}\oplus\bigoplus_{i=1}^r\unit N\otimes U_i^{\otimes2}.\]
Then every additive, multiplicative $f$ with $f(\unit n)=n$ satisfies
\[f(T_N)-f(S_N)=N\cdot D(f)-1,\qquad D(f):=\sum_{i=1}^r\big(f(U_i)-a_i\big)^2 .\]
\end{lemma}

\begin{proof}
$f(S_N)=1+\sum_i2Na_if(U_i)$ and $f(T_N)=N\sum_ia_i^2+N\sum_if(U_i)^2$; subtract and complete the squares.
\end{proof}

If $a_i=f_0(U_i)$ for one spectral point $f_0$, then $D(f_0)=0$ and $f_0(S_N)=f_0(T_N)+1$, so $f_0$ witnesses $S_N\not\asym T_N$; another spectral point $f$ witnesses the same non-relation if and only if $D(f)<1/N$, and it is silent, $f(S_N)\le f(T_N)$, if and only if $D(f)\ge1/N$.

\begin{theorem}[A separating pair]\label{thm:separation}
Let $\theta$ be the uniform weight on $\Bmax$, $m:=2^{10}=1024$, and
\begin{equation}\label{eq:pair}
\begin{aligned}
S&:=\unit1\oplus\unit{32}\otimes\Wire{AB}{m}\oplus\unit{32}\otimes\Wire{CD}{m}\oplus\bigoplus_{e\in\{AC,AD,BC,BD\}}\unit{128}\otimes\Wire{e}{m},\\
T&:=\unit{16896}\oplus\bigoplus_{e\in\Epairs}\Wire{e}{m^2}.
\end{aligned}
\end{equation}
Then
\[\Fth(S)=33793>33792=\Fth(T),\]
so $S\not\pM T$ by \cref{cor:fourlegs}, while $f(S)<f(T)$ for every $f\in\Kfam$.
\end{theorem}

\begin{proof}
This is \cref{lem:gadget} with $r=6$, $U_e:=\Wire{e}{m}$, $a_e:=m^{a^*(e)}$, that is $a=(16,16,64,64,64,64)$, $\sum_ea_e^2=2\cdot256+4\cdot4096=16896$, $N=1$, and $U_e^{\otimes2}\cong\Wire{e}{m^2}$.

By \cref{lem:W4shadow}, $\Fth(U_e)=a_e$, so $D(\Fth)=0$ and $\Fth(S)=\Fth(T)+1$; explicitly
\[\Fth(S)=1+2\cdot32\cdot16+4\cdot128\cdot64=33793\quad\text{and}\quad\Fth(T)=16896+2\cdot16^2+4\cdot64^2=33792.\]

Let $f\in\Kfam$ with shadow $\alpha_f$; $f$ is a spectral point, so \cref{lem:gadget} applies to it. By \cref{prop:Kaway} some $e\in\Epairs$ has $|\alpha_f(e)-a^*(e)|\ge\rho_\infty$, and then
\[|f(U_e)-a_e|=m^{a^*(e)}\,|m^{\alpha_f(e)-a^*(e)}-1|\ge m^{2/5}\big(1-m^{-\rho_\infty}\big),\]
since $|m^\delta-1|\ge1-m^{-|\delta|}$ for all real $\delta$. With $m=2^{10}$: $m^{2/5}=16$ and $2^{10\rho_\infty}=2^{0.144}\ge1+0.144\ln2>1.0997$, so $1-m^{-\rho_\infty}>0.0906$ and $D(f)\ge(16\cdot0.0906)^2>2.1$. Hence $f(T)-f(S)=D(f)-1>1.1>0$.
\end{proof}

The margin $\rho_\infty$ enters only through the dimension of the wires: for a shadow at $\ell_\infty$-distance $\rho$ from $a^*$, a wire dimension $m=2^{5j}$ with $2^{2j}(1-2^{-5j\rho})\ge1$ makes $N=1$ sufficient, so the required $j$ grows like $\frac12\log_2(1/\rho)$.

%% file: sections/sec9_scope.tex
\section{Scope}\label{sec:scope}

\subsection{Where the hypothesis on \texorpdfstring{$\cB$}{B} enters}\label{sec:hypothesis}

The hypothesis that at most one internal cut is present enters the proof of \cref{thm:M} in two ways.

The first is the input (V3). \Cref{prop:VZ51} admits one spectral point $f$ next to the flattening ranks at single legs. If two cuts $S_0$, $S_1$ remain internal after merging along $p(\cB)$, then
\[\wP=R_{S_0}^{\theta_0}R_{S_1}^{\theta_1}\prod_iR_i^{\theta_i}\]
is not of this form, and for the families of \cref{prop:V3fails} no spectral point agrees with $\wP$ on $\Irr_p$.

The second is the configuration of nodes in \cref{thm:K}. In step (g) the projectors at the leaves act on single legs, and the remainder $r$ that they leave is estimated at the one node $S_0$ by \cref{lem:G}. With two internal nodes $r$ would have to be split into a part of small rank at $S_0$ and a part of small rank at $S_1$, and the single-leg projectors used there do not provide such a splitting. So the present argument does not cover two internal nodes, even if (V1)--(V3) are given.

\subsection{The obstruction for two internal cuts}\label{sec:obstruction}

Recall the family
\[\Bbr=\{A|BCDE,\,C|ABDE,\,E|ABCD,\,AB|CDE,\,CD|ABE\}\]
of \cref{ex:fivelegs}, and let $\BX:=\Bbr\cup\{B|ACDE,\,D|ABCE\}$; both have $p(\cB)$ the partition into singletons and the two disjoint internal cuts $AB|CDE$ and $CD|ABE$.

\begin{proposition}[Failure of the input for two disjoint non-$p$-singleton cuts]\label{prop:V3fails}
Let $\cB$ be $\Bbr$ or $\BX$ and let $\theta\in\Pd(\cB)$ have $\theta(b)>0$ for all $b\in\cB$; put $x:=\theta(AB|CDE)$ and $y:=\theta(CD|ABE)$. Let $m\ge2$ be even, let $\sigma$ be a fixed-point-free involution of $[m]$, and in $U:=\C^m$ with basis $e_1,\dots,e_m$ put
\[u:=\sum_{i=1}^me_i\otimes e_{\sigma(i)},\qquad v:=\sum_{i=1}^me_i\otimes e_i\otimes e_i,\]
\[a_1:=u_{AB}\otimes v_{CDE},\qquad a_2:=v_{ABE}\otimes u_{CD},\qquad a:=a_1+a_2\in U^{\otimes5},\]
where the subscripts indicate the legs carrying the factors. Then $a,a_1,a_2$ are jointly irreducible $0/1$ integral tensors, $a\restr_\Z a_1\oplus a_2$, their flattening ranks at the seven cuts of $\BX$ are
\begin{center}
\begin{tabular}{@{}lccccccc@{}}
\toprule
 & $A$ & $B$ & $C$ & $D$ & $E$ & $AB$ & $CD$\\
\midrule
$a$ & $m$ & $m$ & $m$ & $m$ & $m$ & $m+1$ & $m+1$\\
$a_1$ & $m$ & $m$ & $m$ & $m$ & $m$ & $1$ & $m$\\
$a_2$ & $m$ & $m$ & $m$ & $m$ & $m$ & $m$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
and
\[\wt(a)>\wt(a_1)+\wt(a_2)\quad\text{if and only if}\quad(m+1)^{x+y}>m^x+m^y,\]
which holds as soon as $m^{\min(x,y)}>2$. For such an $m$, which exists for every $\theta$, the weight $\wt$ is not $\Irr_5$-good and $\Fth(a)<\wt(a)$.
\end{proposition}

\begin{proof}
Let $\omega$ be a primitive cube root of unity; we may take $\sigma$ to be $2j-1\leftrightarrow2j$. Let $G\subseteq GL(U)$ be generated by the diagonal matrices $g_j$ ($1\le j\le m/2$) with entry $\omega$ at $2j-1$, entry $\omega^2$ at $2j$ and $1$ elsewhere, together with the permutation matrices of the centralizer $S_2\wr S_{m/2}$ of $\sigma$ in $S_m$.

Each $g_j$ fixes $u$, since the two entries of a pair contribute $\omega\cdot\omega^2=1$, and fixes $v$, since $\omega^3=1$; each permutation of the centralizer fixes $u$ because it commutes with $\sigma$, and fixes $v$ because $v$ is the diagonal. Hence $a_1$, $a_2$ and $a$ are invariant under the simultaneous action $g^{\otimes5}$ of $G$.

The characters of the diagonal subgroup $\mu_3^{m/2}$ on the lines $\C e_i$ are pairwise distinct, so every $G$-invariant subspace of $U$ is spanned by a subset of the $e_i$; the centralizer of $\sigma$ acts transitively on $[m]$, so $U$ is irreducible.

Each of $a,a_1,a_2$ is a nonzero invariant tensor, so each of its leg supports is a nonzero invariant subspace, that is, all of $U$: the three tensors are concise and jointly irreducible, and all five singleton ranks equal $m$.

The entries are $0$ and $1$, and $a=a_1+a_2$ is a sum in one space, so $a\restr_\Z a_1\oplus a_2$ (\cref{sec:tensors}).

The ranks at $AB|CDE$ and $CD|ABE$ are multiplicative over the two factors of $a_1$ and of $a_2$.

For $a_1$: the $AB$-flattening is the product of the $AB$-flattening of $u_{AB}$, a column vector of rank $1$, with that of $v_{CDE}$, a row vector of rank $1$, so $R_{AB}(a_1)=1$; the $CD$-flattening has rank $1$ on the factor $u_{AB}$ and rank $\dim\Span\{e_l\otimes e_l\}=m$ on the factor $v_{CDE}$, so $R_{CD}(a_1)=m$.

The tensor $a_2$ is obtained from $a_1$ by exchanging the pairs $(A,B)$ and $(C,D)$, which exchanges the two cuts and fixes $a$, so the rows of $a_1$ and $a_2$ are as stated and $R_{AB}(a)=R_{CD}(a)$.

For $a$, contracting the legs $C,D,E$ against a functional $\varphi$ gives
\[a(\cdot,\cdot,\varphi)=\left(\sum_l\varphi(e_l,e_l,e_l)\right)u+\sum_l\big\langle u,\varphi(\cdot,\cdot,e_l)\big\rangle\,e_l\otimes e_l .\]
Since $\sigma$ has no fixed point, $u$ has no diagonal entry, so the $m+1$ vectors $u$ and $e_l\otimes e_l$ ($l\in[m]$) are linearly independent; taking for $\varphi$ the dual basis vector at $(i,\sigma(i),l_0)$ produces $e_{l_0}\otimes e_{l_0}$ and the one at $(l,l,l)$ produces $u$, so all $m+1$ are in $\supp_{AB}(a)$ and $R_{AB}(a)=m+1$.

The five singleton ranks are equal to $m$ for all three tensors, so the singleton cuts of $\cB$, whose weights sum to $1-x-y$, contribute the common factor $c:=m^{1-x-y}$, and
\[\wt(a)=c\,(m+1)^{x+y},\qquad \wt(a_1)=c\,m^y,\qquad \wt(a_2)=c\,m^x .\]
If $s:=\min(x,y)$ and $t:=\max(x,y)$ satisfy $m^s>2$, then $(m+1)^{x+y}>m^{s+t}=m^sm^t>2m^t\ge m^x+m^y$; and since $x,y>0$ there is an even $m>2^{1/s}$. For such an $m$ the inequality $\wt(a)>\wt(a_1)+\wt(a_2)$ with $a,a_1,a_2\in\Irr_5$ and $a\restr_\Z a_1\oplus a_2$ contradicts the definition of $\Irr_5$-goodness, and no spectral point agrees with $\wt$ on $\Irr_5$.

Finally $\Fth\in\DC{5}$ and $\Fth\le\wt$ by \cite[Thm.~6.8]{VZ-2611}, so by additivity and monotonicity $\Fth(a)\le\Fth(a_1)+\Fth(a_2)\le\wt(a_1)+\wt(a_2)<\wt(a)$.
\end{proof}

\Cref{prop:V3fails} shows a failure of the equality used in the proof of \cref{thm:M}, not of modularity: whether $\Fth$ is modular for a laminar family with two or more internal cuts is not known.

The case $m=2$ is the tensor of \cite[Ex.~6.2]{VZ-2611}, used there for the family $\{AB|CDE,\,CD|ABE\}$, which lies in $\cC$ (\cref{ex:fivelegs}): there $\wt$ is not $\Irr_5$-good, but the goodness needed for \cref{thm:M} is that of $\wP$ on the three merged legs, which holds by \cref{prop:VZ51}. Larger $m$ are needed to cover all weights with $x,y>0$.

\begin{remark}[Two crossing cuts]\label{rem:crossing}
The same mechanism applies to two crossing cuts on four legs. Let $\Phi:=\sum_{j\le d}e_j\otimes e_j$ with $d\ge3$, $a_1:=\Phi_{AB}\otimes\Phi_{CD}$, $a_2:=\Phi_{AC}\otimes\Phi_{BD}$ and $a:=a_1+a_2$.

The group of signed $d\times d$ permutation matrices, acting by $g$ on $A,D$ and by $g^{-\top}=g$ on $B,C$, makes $a,a_1,a_2$ jointly irreducible, $a\restr_\Z a_1\oplus a_2$, and $w:=R_{AB|CD}^{1/2}R_{AC|BD}^{1/2}$ has
\[w(a)=d^2>2d=w(a_1)+w(a_2).\]

So no spectral point agrees with $w$ on $\Irr_4$, and the geometric mean of the ranks at two crossing cuts is not the restriction of a laminar functional.
\end{remark}

\subsection{Other weights and dependence on the literature}\label{sec:range}

The separation of \cref{sec:separation} concerns the uniform weight on $\Bmax$. For another weight $\theta$ with positive entries on $\Bmax$ the shadow $\alpha_\theta$ satisfies $\alpha_\theta(AB)+\alpha_\theta(CD)=1-\theta(AB|CD)<1$ and has entries in $(0,1)$, so the arguments for (K1)--(K3) in \cref{prop:Kaway} give a positive distance; whether the shadows of (K4) and (K5) avoid every such $\alpha_\theta$ is not settled here.

From \cite{Eto-ITK} the proof of the main theorem uses only the definition of $\pM$ and the elementary identity quoted after \cref{def:pM}. The separation uses the shadow formulas for the points of modular flats, but not the theorems on their existence. The proofs of \cref{thm:M,thm:K,thm:transfer,thm:separation} use neither the fact that $\pM$ is a preorder compatible with $\oplus$ and $\otimes$ \cite[Lemma~5.2]{OAI-ATG} nor the inclusion ${\asym}\subseteq{\pM}$ \cite[Prop.~4.12]{Eto-ITK}, which enters only \cref{lem:Q413}.

\section*{Formalization}\label{sec:lean}
All numbered statements of this paper, including the quoted results \cref{thm:strassen,prop:lowerQF,prop:upperQF,prop:singletonQF,thm:VZ24,prop:VZ51,lem:VZ64,thm:VZ68}, the examples, and the statements on complex tensors, have been checked in Lean~4 against the Mathlib library, with no axioms beyond the standard ones of Lean; no statement enters as a hypothesis. Results from the literature that are cited but not used in the formalized proofs have not been formalized, among them the existence and the modularity of the points of \textup{(K4)} and \textup{(K5)} in \cref{def:K}. The development is available from the author on request.

\section*{Use of AI tools}
This work was carried out with AI tools under the author's direction. The reading of the sources, the derivations and the drafting of this paper were done with Anthropic's Claude models (Claude Fable~5.1 and~5.2 and Claude Opus~5.5 and~5.6, in Claude Code). The author is responsible for the content.

%% file: paperM.bbl
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\providecommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem[Alp]{ALP-LEAN}
Levent Alp\"oge, {Anonymous}, and {Claude (Anthropic)}, \emph{Lean source
  \texttt{project-zeros} ({D}ecember 2026 arithmetic statements)}, Source
  archive (14 tarballs) with SHA-256 manifest and verification record,
  distributed by A.~V. Sutherland,
  \url{https://math.mit.edu/~drew/alpoge-anon-claude/}; retrieved December 15,
  2026; Lean 4 v4.34.1, Mathlib \texttt{d13f23b7}.

\bibitem{BCFLN-2604}
Alonso Botero, Matthias Christandl, Thomas~C. Fraser, Itai Leigh, and Harold
  Nieuwboer, \emph{On quantum functionals for higher-order tensors}, arXiv
  preprint arXiv:2604.18283, version 2, September 18, 2026.
  \doi{10.48550/arXiv.2604.18283}

\bibitem{CVZ-2018}
Matthias Christandl, P\'eter Vrana, and Jeroen Zuiddam, \emph{Universal points
  in the asymptotic spectrum of tensors}, J. Amer. Math. Soc. \textbf{36}
  (2023), no.~1, 31--79, Numbering of arXiv:1709.07851v3 is used; conference
  version STOC 2018, 289--296. \doi{10.1090/jams/996} \arxiv{1709.07851}

\bibitem{Eto-ITK}
Tokuhiro Eto, \emph{The integers we thought we knew: arithmetic tensor geometry
  through the proofs of {A}lp\"oge and {OpenAI}}, arXiv preprint
  arXiv:2612.39031, version 1, December 23, 2026.
  \doi{10.48550/arXiv.2612.39031}

\bibitem{Gehring-RTR}
David Gehring, \emph{Rational tensor restrictions: partial results on {E}to's
  {Q}uestion~4.7}, Lean~4 development, research pre-release v0.1.0 (commit
  \texttt{c260605}, December 20, 2026),
  \url{https://github.com/skippyssk/RationalTensorRestrictions}.

\bibitem{Gehring-Q47}
\bysame, \emph{Two cases of {E}to's {Q}uestion~4.7 --- {M}odular comparison and
  exact asymptotic restriction of rational three-tensors}, Hexagon preprint
  hexagon:2612.06053v1, \url{https://hexagonmath.org/2612.06053v1}, December
  22, 2026.

\bibitem{James-1978}
G.~D. James, \emph{The representation theory of the symmetric groups}, Lecture
  Notes in Mathematics, vol. 682, Springer, Berlin, 1978.
  \doi{10.1007/BFb0067708}

\bibitem[ATG]{OAI-ATG}
{OpenAI}, \emph{Arithmetic tensor geometry}, OpenAI Math Release preprint,
  December 11, 2026 edition (title page dated December 9, 2026),
  \url{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}
  (commit \texttt{0a7d702}).

\bibitem{Regge-1961}
T.~Regge, \emph{General relativity without coordinates}, Nuovo Cimento
  \textbf{19} (1961), no.~3, 558--571. \doi{10.1007/BF02733251}

\bibitem{SDW-2601}
Keiya Sakabe, Mahmut~Levent Do\u{g}an, and Michael Walter, \emph{Strassen's
  support functionals coincide with the quantum functionals}, arXiv preprint
  arXiv:2601.21553, version 2, October 2, 2026; accepted to FOCS 2026.
  \doi{10.48550/arXiv.2601.21553}

\bibitem{Schneider-2014}
Rolf Schneider, \emph{Convex bodies: The {B}runn--{M}inkowski theory}, second
  expanded ed., Encyclopedia of Mathematics and its Applications, vol. 151,
  Cambridge University Press, Cambridge, 2014. \doi{10.1017/CBO9781139003858}

\bibitem{Schoenberg-1935}
I.~J. Schoenberg, \emph{Remarks to {M}aurice {F}r\'echet's article ``{S}ur la
  d\'efinition axiomatique d'une classe d'espace distanci\'es vectoriellement
  applicable sur l'espace de {H}ilbert''}, Ann. of Math. (2) \textbf{36}
  (1935), no.~3, 724--732. \doi{10.2307/1968654}

\bibitem{Strassen-1988}
Volker Strassen, \emph{The asymptotic spectrum of tensors}, J. Reine Angew.
  Math. \textbf{384} (1988), 102--152. \doi{10.1515/crll.1988.384.102}

\bibitem{VZ-2611}
P\'eter Vrana and Jeroen Zuiddam, \emph{The asymptotic spectrum of tensors is
  connected}, arXiv preprint arXiv:2611.34664, version 1, November 25, 2026.
  \doi{10.48550/arXiv.2611.34664}

\bibitem{WZ-survey}
Avi Wigderson and Jeroen Zuiddam, \emph{Asymptotic spectra: theory,
  applications, and extensions}, Bull. Amer. Math. Soc. (N.S.) \textbf{63}
  (2026), no.~2, 199--331. \doi{10.1090/bull/1880}

\end{thebibliography}
